\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.3in,textheight=9in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage{booktabs}
\usepackage{color}
\usepackage{microtype}
\usepackage[unicode,hidelinks,hypertexnames=false]{hyperref}

\date{2027-01-02}
\makeatletter
\let\PublicationDate\@date
\makeatother
\hypersetup{
  pdftitle={Hybrid Supremum-Norm Bounds for GL(2) at Arbitrary Level and Spectral Savings over Number Fields},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Hecke-Maass newforms and spectral fourth moments (\PublicationDate)},
  pdfkeywords={automorphic forms, hybrid bounds, sup norms, fourth moments, number fields}
}
\newtheorem*{theoremQ}{Theorem Q}
\newtheorem*{theoremR}{Theorem R}
\newtheorem*{theoremF}{Theorem F}
\newtheorem*{corollary}{Corollary}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title{Hybrid Supremum-Norm Bounds for \(\mathrm{GL}(2)\)\\
  at Arbitrary Level and Spectral Savings\\
  over Number Fields}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}

\begin{document}
\color{black}
\maketitle

\begin{abstract}
For a probability-normalized Hecke--Maass newform \(\phi\) of trivial
central character on \(\Gamma_0(N)\backslash\mathbb H\), we prove
\(\|\phi\|_\infty\ll_\varepsilon (N\lambda_\phi)^{1/4+\varepsilon}\)
for every \(N\ge1\), where \(\lambda_\phi=1/4+t_\phi^2\) is the
Laplace eigenvalue. The bound holds throughout the quotient.
We obtain the corresponding product bound at every ideal level
over a fixed totally real field of narrow class number one, with
no restriction on the relative sizes of the spectral parameters.
At an intermediate cusp the width determines the spacing of Fourier
frequencies, while a second modulus governs the variation of the
Whittaker function over units. The same modulus enters the count
of short nilpotent matrices in the theta integral and hence the
effective height. Over \(\mathbb Q\) the spectral fourth moment in
the newspace for \(|t_\phi|\le T\), \(T\ge3\), is
\(\ll_\varepsilon NT^2(NT)^\varepsilon\) at points of effective
height \(O(N^{-1/2})\). The square-free difference estimate yields
Chamizo's Conjecture~1.1 at every fixed point for the modular group
and \(\Gamma_0(2)\) in a Hecke eigenbasis. At square-free level over
any fixed number field, including fields with complex places, a
separate amplified argument saves an explicit power of the spectral
product over the smaller applicable bound of Blomer, Harcos, Maga
and Mili\'cevi\'c in specified hybrid ranges.
\end{abstract}

\section{The hybrid problem}\label{sec:1}

At level \(p^{2a}\) a cusp of denominator \(p^a\) has width one.
The Fourier coefficients there can nevertheless vary over units modulo
\(p^a\). To see how this affects concentration, we first use a theta
integral to compare \(|f(z)|^2\) and \(|f(w)|^2\). Averaging in \(w\)
gives a fourth moment that controls \(f(z)\) at low height. Higher
in a cusp we estimate the Fourier expansion directly. In Part~II
we return to square-free level and use amplification to improve
the spectral exponent.

All newforms below are cuspidal, have trivial central character and
exact level, and have norm one for invariant probability measure.
We write \(\preceq\) for \(\ll_{F,\varepsilon}\) with an additional
factor \((NB)^\varepsilon\) for every \(\varepsilon>0\), unless the
parameters are specified locally. The ground field is fixed.
Over \(\mathbb Q\) the spectral product \(B\) is a single shifted
spectral parameter.

\subsection*{Arbitrary level}

For a weight-zero form \(f\) of either reflection parity write
\(\lambda_f=1/4+t_f^2\) and \(T_f=1+|t_f|\).
Given a primitive column \((r,s)^t\in\mathbb Z^2\), put
\[
 k_s=\frac{N}{(N,s^2)},\quad c_s=(s,N),\quad
 D_s=(c_s,N/c_s),\quad Y_s(z)=\frac{\Im z}{k_s|r-sz|^2}.
\]
The numerator \(r\) is implicit in \(Y_s\). Define
\[
 H(z)=\sup_{(r,s)=1}Y_s(z),\qquad
 H_{\mathrm{eff}}(z)=\sup_{(r,s)=1}\frac{Y_s(z)}{\sqrt{D_s}}.
\]
At square-free level \(D_s=1\), and \(H\) is the maximum
Atkin--Lehner height.

\begin{theoremQ}
For every integer \(N\ge1\) one has
\begin{equation}\label{eq:q1}
 \|f\|_\infty\ll_\varepsilon (NT_f)^\varepsilon N^{1/4}T_f^{1/2}
 \ll_\varepsilon (N\lambda_f)^{1/4+\varepsilon}.
\end{equation}
For \(T\ge3\), let \(\mathcal B_N(T)\) be a probability-orthonormal
Hecke basis of the newspace with \(|t_f|\le T\). For all \(z,w\)
one has
\begin{equation}\label{eq:q2}
 \begin{aligned}
 \sum_{f\in\mathcal B_N(T)} |f(z)|^4
   &\preceq NT^2\bigl(1+NH_{\mathrm{eff}}(z)^2\bigr),\\
 \sum_{f\in\mathcal B_N(T)} (|f(z)|^2-|f(w)|^2)^2
   &\preceq NT^2\bigl(1+NH_{\mathrm{eff}}(z)^2+NH_{\mathrm{eff}}(w)^2\bigr).
 \end{aligned}
\end{equation}
Here \(B=T\). In particular, the scale \(NT^2\) up to epsilon
holds whenever each indicated effective height is \(O(N^{-1/2})\).
\end{theoremQ}

The uniform spectral gap \cite[Theorem~1]{BB} gives
\(\lambda_f\asymp T_f^2\), including the complementary spectrum.
The pointwise bound has no height restriction. A uniform fourth
moment of the same order with the height terms omitted remains open.

Now let \(F\) be totally real of degree \(d\) and narrow class
number one, for instance \(\mathbb Q(\sqrt5)\). Write \(O\) for its
integers, \(\mathrm N\) for ideal norm and
\(\mathcal P(x)=\prod_{v\mid\infty}|x_v|\), also for tuples of
lengths. Let \(\mathfrak n\ne0\) be integral of norm \(N\), and
let \(X=\Gamma_0(\mathfrak n)\backslash\mathbb H^d\).
For \((r,s)=O\) put
\[
 \begin{gathered}
 \mathfrak k_s=\mathfrak n/(\mathfrak n,(s^2)),\quad
 \mathfrak c=(s,\mathfrak n),\quad
 \mathfrak d_s=(\mathfrak c,\mathfrak n/\mathfrak c),\quad
 D_s=\mathrm N\mathfrak d_s,\\
 Y_s(z)=\frac{\mathcal P(\Im z)}
 {\mathrm N\mathfrak k_s\,\mathcal P(r-sz)^2},\qquad
 H(z)=\sup_{(r,s)=O}Y_s(z),\qquad
 H_{\mathrm{eff}}(z)=\sup_{(r,s)=O}\frac{Y_s(z)}{\sqrt{D_s}} .
 \end{gathered}
\]
Both suprema are attained. Units preserve these expressions and
balance the local lengths within a bounded product box, where
discreteness applies.

In Theorem~R we diagonalize the full unramified \(\mathrm{GL}_2\)
Hecke algebra. For every \(\mathfrak p\nmid\mathfrak n\), choose a
totally positive generator \(\pi\) of \(\mathfrak p\). The operator
at \(\mathfrak p\) sums over the left \(\Gamma_0(\mathfrak n)\)-cosets
of integral matrices of determinant \(\pi\) with lower-left entry
in \(\mathfrak n\), with normalization \((\mathrm N\mathfrak p)^{-1/2}\).
We take simultaneous eigenvectors in cuspidal representations of
exact adelic conductor \(\mathfrak n\) and trivial central character,
on the finite newvector line and the rotation-fixed line at each
real place.

\begin{theoremR}
For spherical Hecke--Maass newforms on \(X\), take \(T_v\ge3\),
\(B=\prod_v T_v\) and a probability-orthonormal Hecke newbasis
\(\mathcal B\) with \(|t_{f,v}|\le T_v\) at every real place.
Then
\begin{equation}\label{eq:q3}
 \begin{aligned}
 \sum_{f\in\mathcal B}|f(z)|^4
 &\preceq NB^2(1+NH_{\mathrm{eff}}(z)^2),\\
 \sum_{f\in\mathcal B}(|f(z)|^2-|f(w)|^2)^2
 &\preceq NB^2(1+NH_{\mathrm{eff}}(z)^2+NH_{\mathrm{eff}}(w)^2).
 \end{aligned}
\end{equation}
At every ideal level, with \(B_f=\prod_v(1+|t_{f,v}|)\), one has
\begin{equation}\label{eq:q4}
 \|f\|_\infty\ll_{F,\varepsilon}(NB_f)^\varepsilon N^{1/4}B_f^{1/2}.
\end{equation}
There is no comparability condition on the local parameters.
\end{theoremR}

The difference estimate comes first, with \(H\) in place of
\(H_{\mathrm{eff}}\). Averaging and the Fourier expansion then give
the ordinary moments and both individual bounds in
Section~\ref{sec:q8.3}. The refinement in Section~\ref{sec:q8.4}
concerns the moments alone. Narrow class number one gives a single
classical component and totally positive generators, unique up to
square units. Part~II allows arbitrary class groups and signatures.

\subsection*{The spectral aspect at square-free level}

For a fixed number field \(F\), put \(d=[F:\mathbb Q]\) and
\(m=[F:F_0]\), where \(F_0\) is the largest totally real subfield.
Write \(B=\prod_{v\mid\infty}(1+\lambda_v)^{e_v/2}\), with
\(e_v=1\) at real places and \(2\) at complex places.
For spherical newforms of square-free level, Theorem~F in
Section~\ref{sec:7} saves a factor \(B^{\eta/2}\) over the smaller
applicable bound of Blomer--Harcos--Maga--Mili\'cevi\'c
\cite{BHMM}. Here \(\eta>0\) is explicit. For totally real fields
the result is \(N^{1/3}B^{5/12-\eta/2}\) up to epsilon for
\(N\le B^{1/40}\). For \(m\ge2\) the saving holds throughout
\(N\le B^{1/(100d(4m-2))}\), with a further range when the
complex part of \(B\) is small. This is useful where the
spectral exponent in \eqref{eq:q4} would be too large.

\subsection*{Earlier work and the two arguments}

On fixed compact congruence surfaces attached to indefinite
quaternion division algebras over \(\mathbb Q\), Iwaniec and Sarnak
\cite[Theorem~0.1]{IS} obtained the exponent \(5/24\) in the
Laplace eigenvalue for Hecke eigenfunctions. Templier \cite{T} proved the
square-free hybrid bound over \(\mathbb Q\). At general level,
the comparison with Saha \cite{S} over \(\mathbb Q\) and Assing
\cite{A} over number fields depends on the norm \(N_2\) of the
square-free remainder of the level after removal of its largest
square divisor. On the common hypotheses, their individual bounds
already give ours for \(N_2\ll B_f\), where \(B_f=T_f\) over
\(\mathbb Q\). In this range the additional information lies in
the fourth moments and their dependence on the cusps.
Section~\ref{sec:q9} gives the comparison on both sides of
\(N_2=B_f\). The large values in \cite{TL,S0} illustrate the role
of the central character.

Khayutin--Steiner \cite{KS} and Khayutin--Nelson--Steiner \cite{KNS}
developed the theta method for fourth moments. The phase in Steiner's
spectral weight \cite{St} imposes a second restriction on pairs of
matrices of equal determinant. We count the pairs needed here in
the split case. The square-free treatment already gave the rational
individual bound and the spectral savings of Part~II. Its low-height
difference estimate also implies the fixed-point corollary of
Section~\ref{sec:q9} by compact averaging and a calculation in the
oldspace at level two.

The extension to arbitrary level in Part~I must account for distinct
translation orbits of the same width and for common prime factors
of complementary level divisors. The divisor attached to the cusp
of integration determines the lattice in the theta sum
(Sections~\ref{sec:q2}--\ref{sec:q4}). We combine sector counts across the
real places, where the thin directions may differ, and treat equal
squared traces by a separate plane count. The Fourier expansion in
Section~\ref{sec:q8} uses a cusp chosen independently, according to
the evaluation point.

Blomer, Harcos and Mili\'cevi\'c \cite{BHM} obtained hybrid savings
on arithmetic hyperbolic three-manifolds. Over a general number
field, the two bounds of \cite{BHMM} depend differently on the real
and complex parameters. Related problems concern growing
archimedean types \cite{BHMMK} and quaternionic depth \cite{HS}.
For fixed odd \(p\), Assing and Toma \cite[Theorem~1.1]{AT} treat
level \(p^{4n}\) at large eigenvalue, while Fischer
\cite[Theorem~1.1]{Fi} bounds the spatial fourth norm of a single
newform at level \(p^n\) with bounded spectral parameter. The
depth estimate in \cite{WP} carries a factor \(p^{1000}\).
Our fixed-level arguments concern the modular surface \cite{PW1},
Hilbert and Bianchi forms \cite{PW2,PW3} and compact quotients
\cite{PW4,PW5}. When the level varies, each of two pairs of maps
in the amplified second moment must supply a factor \(1/N\).

In \eqref{eq:q2} and \eqref{eq:q3} we sum over forms at prescribed
points. Pham \cite[Theorems~1.4(ii) and~1.5]{Pham} studies spatial
fourth norms and small-scale equidistribution on fixed quotients
assuming results from \cite{OAI}. For the formulation of the
temperedness conjecture see also \cite{gln}. Our proofs use no
theorem from an unrefereed source.

\pagebreak[2]
\part{Fourth moments at arbitrary level}\label{part:one}

\section{The integration cusps and the finite transform}\label{sec:q2}

Throughout Part~I we work in the setting of Theorem~R, allowing
\(F=\mathbb Q\) and both classical parities. The width-one example
in Section~\ref{sec:1} suggests why a list of widths will not suffice.
For the theta integral we need both the number of translation orbits
and the finite Fourier weights in each chart. Put
\[
 R=\begin{pmatrix}O&O\\ \mathfrak n&O\end{pmatrix},\quad
 R(\mathfrak l)=
 \begin{pmatrix}O&\mathfrak l^{-1}\\
 \mathfrak n/\mathfrak l&O\end{pmatrix},
 \qquad \mathfrak l\mid\mathfrak n,\quad \ell=\mathrm N\mathfrak l.
\]
Complete \((r,s)^t\) to \(\sigma\in\mathrm{SL}_2(O)\). Conjugating
\(n(t)=1+tE_{12}\) by \(\sigma\) gives lower-left entry \(-s^2t\).
The translation ideal in this chart is exactly \(\mathfrak k_s\).
Write
\[
 \mathfrak c=(s,\mathfrak n),\qquad
 \mathfrak l=\mathfrak n/\mathfrak c,\qquad
 \mathfrak m=(\mathfrak l,\mathfrak c),\qquad m=\mathrm N\mathfrak m.
\]
Then \(\mathfrak k_s=\mathfrak l/\mathfrak m\). In particular
\(\mathrm N\mathfrak k_s=\ell/m\), which can be much smaller than
\(\ell\). For example, at level \(p^{2a}\) and denominator
\(p^a\), the width is one while \(\ell=p^a\). The integration
height below involves the square of \(\ell\), even in this chart.

\paragraph{A cover with translations and units.} For the theta variable
\(u=x+iy\) it suffices, for each \(\mathfrak l\), to take at most
\(\varphi(\mathfrak m)=|(O/\mathfrak m)^\times|\) charts, each with
\begin{equation}\label{eq:q5}
 x\bmod\mathfrak k_s,\qquad
 Y=\mathcal P(y)\gg_F\ell^2/N,\qquad y_v\asymp_F Y^{1/d}.
\end{equation}
A cusp may occur in more than one chart. Left cosets of \(\Gamma_0(\mathfrak n)\)
in \(\mathrm{SL}_2(O)\) are primitive bottom rows modulo \(\mathfrak n\)
up to unit scaling in the residue ring. This follows by comparing
the bottom left of the quotient, or by lifting elementary matrices.
At a prime \(\mathfrak p\) of norm \(q\) and level exponent \(n\)
let \(j=\min(v(s),n)\).
There are \(q^n\) rows for \(j=0\), one for \(j=n\), and
\(\varphi(\mathfrak p^{n-j})\) for \(0<j<n\), by normalizing the
unit entry. Translation orbits have size \(q^{(n-2j)_+}\).
Division and the Chinese remainder theorem give exactly
\(\varphi(\mathfrak m)\) translation orbits. Take one representative
per orbit, without quotienting again by units.

For any \(u\), the lattice of \((a-bu)_v\) with \(a\in O\),
\(b\in\mathfrak n\) has real covolume \(\asymp_F N\mathcal P(y)\).
Choose a nonzero point minimizing the product of absolute values.
Dirichlet's unit theorem gives attainment as above, and Minkowski
gives \(\mathcal P(a-bu)^2\ll_F N\mathcal P(y)\).
Write \((a,b)=h(r,s)\) with \((r,s)\) primitive, meaning here
\(a=hr,b=hs\). Locally \(v(h)=(n-v(s))_+\), since an extra
common prime could be divided out while retaining
\(b\in\mathfrak n\). Thus \((h)=\mathfrak l\).
Consequently
\[
 \mathcal P(\Im \sigma^{-1}u)
 =\frac{\mathcal P(y)}{\mathcal P(r-su)^2}
 =\frac{\ell^2\mathcal P(y)}{\mathcal P(a-bu)^2}
 \gg_F\frac{\ell^2}{N}.
\]
Multiplying the two columns by reciprocal units balances the
imaginary parts. This preserves the divisor, though it may change
the translation orbit. Reduction by translations now gives
\eqref{eq:q5}. A cover suffices since the integrand is nonnegative.

Over \(\mathbb Q\) this recovers the Atkin--Lehner cusps at
square-free level. Indeed,
\(k_s=N/(N,s)\) and \((s,k_s)=1\). Add a multiple of the first
column of \(\sigma\) to its second to make the bottom-right entry
divisible by \(k_s\). Then
\(\sigma\operatorname{diag}(k_s,1)\) represents an Atkin--Lehner
operator of determinant \(k_s\). Its lower-left entry is divisible
by \(N\) and both diagonal entries by \(k_s\). Conversely, the
determinant condition makes the first column of such an operator,
divided by \(k_s\), primitive of the indicated width. The imaginary
part after applying the inverse is \(Y_s\), proving the asserted
description of \(H\). At arbitrary level the translation orbits
in \eqref{eq:q5} replace this use of Atkin--Lehner operators.

\paragraph{Finite Fourier transform.} Choose a totally positive generator
\(\delta\) of the different and the additive character with archimedean component
\(e(\mathrm{Tr}(x/\delta))\), where \(e(t)=\exp(2\pi i t)\).
Its finite local conductors are the integer rings. Use the split
Weil representation for the determinant on matrices. For the
finite test function \(1_{\widehat R}\) and a chart \(\sigma\)
as above, the transformed function is supported on
\(\widehat{R(\mathfrak l)}\) and has constant absolute value
\(1/\ell\) there. It is fixed by the finite special-linear
level group before transforming.

Indeed the diagonal hyperbolic plane is self-dual. In the off-diagonal
plane with form \(-bc\), Fourier transform in \(b\) only. The test
function becomes \(1_O(h)1_{\mathfrak n}(c)\) locally. The Weil action
in this model is a linear change on \((h,c)\), as is seen on
translations, the diagonal torus and the Fourier involution. With
a choice of sign for \(h\), the new lower condition is
\(C_0 h+D_0 c\in\mathfrak n\), where the acting integral matrix has
unit determinant, \((C_0,\mathfrak n)=\mathfrak c\). Inversion of the
chart matrix changes no lower-left valuation. Both variables must
be integral since the change is unimodular. Solvability means
\(c\in\mathfrak c\), and then \(h\) runs over exactly one coset
of \(\mathfrak l\). Inverting the partial Fourier transform gives
the assertion, also at 2. We retain the possible unit phase on each
matrix. It need not depend only on the determinant.

\section{A projection identity without a square-free hypothesis}\label{sec:q3}

The phase of the theta kernel distinguishes matrices of equal
determinant by a second invariant \(D\). To use this oscillation
we need the projection onto the prescribed newvector line at every
level. At a real place we use the coordinates
\[
 \begin{gathered}
 X=[a,b,c]+d_0=\begin{pmatrix}d_0+c&b+a\\ b-a&d_0-c\end{pmatrix},
 \qquad w=(b,c),\\
 p=a^2+|w|^2+d_0^2,\quad
 \tau=\det X=a^2-|w|^2+d_0^2,\quad D=p^2-\tau^2 .
 \end{gathered}
\]
Thus \(D=4(a^2+d_0^2)|w|^2\). The letter \(p\) in a real formula
denotes half the squared Frobenius norm. At one real place take
\begin{equation}\label{eq:q6}
 \begin{gathered}
 \alpha=\pi/2-1/T_v,\quad c_*=2\pi\cos\alpha,\quad b_*=2\pi\sin\alpha,\\
 G(p,\tau)=e^{-c_*p}\cos(b_*\sqrt{p^2-\tau^2}),\\
 \Phi(p,\tau)=-\frac1{\sqrt2\pi}\int_0^\infty
 G_p(p+u,\tau)\frac{du}{\sqrt u}.
 \end{gathered}
\end{equation}
This is Steiner's spectral choice \cite[Sections~4--6]{St}
written by Abel inversion. We give the necessary properties here.
The function \(\Phi\) is Schwartz in the matrix entries for each fixed parameter, since
the cosine is smooth in the squared argument with polynomially bounded
derivatives on the positive half-line and \(c_*>0\). The function
is bi-rotation invariant and has Weil weight zero. For the latter,
the infinitesimal rotation equation for the determinant model is
\[
 (\tau\partial_{pp}+2p\partial_{p\tau}+2\partial_\tau+
 \tau\partial_{\tau\tau})\Phi=4\pi^2\tau\Phi .
\]
The operator on the left is one fourth of the wave operator with signs
\((+,-,-,+)\) in these coordinates, by the chain rule. For \(G\)
the same equation holds with coefficient 1 on \(\partial_\tau\),
by \(4u f''+2f'=-b_*^2 f\) for \(f(u)=\cos(b_*\sqrt u)\).
Differentiate in \(p\) and integrate with the Abel weight.
The shift of \(2p\) produces \(-2uG_{pp\tau}\), giving one copy of
\(G_{p\tau}\) after integration by parts. This proves the displayed
equation. The infinitesimal equation suffices by connectedness.
For the character scaled by \(1/\delta_v\) use the matrix argument
divided by \(\sqrt{\delta_v}\).

Let \(g_j\) in the product of the real special linear groups send
the base point \((i,\ldots,i)\) to \(z_j\). Put
\begin{equation}\label{eq:q7}
 \begin{gathered}
 \Theta(z_1,z_2;u)=
 \sum_{X\in R}e(\mathrm{Tr}(x\det X/\delta))
 \prod_v y'_v\Phi_v(y'_v p_v,y'_v\det X_v),\\
 y'_v=y_v/\delta_v,\qquad p_v=p(g_{1,v}^{-1}X_vg_{2,v}).
 \end{gathered}
\end{equation}
Its constant scalar convention includes \(\prod\delta_v^{-1}\).
It is automorphic in each variable. For the third this is the
ordinary split theta transformation (Poisson summation on matrices,
or \cite[Appendix~A, (A.4)]{KNS} with the above local character).
The two split hyperbolic planes have trivial Weil index. The finite
calculation of Section~\ref{sec:q2} gives precisely the level invariance and the chart
expansions for arbitrary exponents. For the first two variables use
left and right multiplication preserving \(R\).

We prove the projection in classical coordinates. This also avoids
applying the square-free newvector assertion of \cite{KNS} to a larger
level. Write \(V=\operatorname{vol}(X)\) in ordinary product area,
so \(V\asymp_F N\prod_{\mathfrak p\mid\mathfrak n}(1+1/\mathrm N\mathfrak p)\),
by the bottom-row index. Integrals denoted by \(d\mu\) use probability.
For a real newform \(f\) of probability norm one,
\begin{equation}\label{eq:q8}
 \begin{gathered}
 \int_X\Theta(z_1,z_2;u)f(u)\,d\mu(u)=c_f f(z_1) f(z_2),\\
 |c_f|\gg_{F,\varepsilon} V^{-1}(NB)^{-\varepsilon}
 \qquad (|t_{f,v}|\le T_v \text{ for all }v).
 \end{gathered}
\end{equation}
A change of phase of a newform leaves its diagonal squared modulus
unchanged.

\subsection{Why only one eigenline occurs}\label{sec:q3.1}

Let \(\mathfrak p=(\pi)\nmid\mathfrak n\), with \(\pi\) totally
positive, and put \(q=\mathrm N\mathfrak p\). The normalized operator
specified before Theorem~R gives the same function when applied to
any of the three variables in \eqref{eq:q7}. Indeed, the determinant-\(\pi\)
left cosets in \(R\) are classified by the row line modulo \(\pi\), since two with
the same line have integral quotient in the level group. All lines occur by multiplying
\(\operatorname{diag}(\pi,1)\) on the right by special linear
matrices inducing the desired change of row line modulo
\(\pi\) and the identity at the level. In the third variable use the upper triangular list
\((\pi u)\), \(((u+b)/\pi)_{b\bmod\pi}\). Reindex the first term by
\(X\mapsto\pi X\). With common prefactor \(q^{-1/2}\) times the product
of the \(y'_v\), and matrix argument scaled by \(1/\sqrt{\pi_v}\),
the multiplicity at \(X\in R\) is
\[
 1_{\pi\mid\det X}+q\,1_{X\in\pi R}.
\]
The sum over \(b\) here uses self-duality for the chosen character.
In the first variable the substitutions are
\(X\mapsto\operatorname{adj}(A)X\). The column image of the adjugate
modulo \(\pi\) runs through the lines, so the multiplicities are
exactly the same. In the second use \(X\mapsto XA\) and the row
lines. At level primes the substitutions are bijective on the
local order. This proves the identity.

Before invoking the spectral decomposition we must rule out a
possible term of linear growth at each cusp.
The kernel has polynomial growth on products of cusp regions,
immediately by the Schwartz estimate on a lattice with basis and
inverse basis of polynomial size, using the finitely many transformed
lattices at fixed level. Pairing in a variable against a cusp form
therefore converges absolutely. For either physical variable in a
fixed cusp, with balanced imaginary parts of product \(R_1\to\infty\)
and bounded real parts, its expansion after pairing in the third
variable has the form
\begin{equation}\label{eq:q9}
 a R_1+O_j(R_1^{-j})\quad\text{for every }j.
\end{equation}
Here the other point is fixed, and the leading coefficient is
independent of the balanced ratios and real parts. For example,
after the integral cusp change in the first variable, the bottom
row of the matrix is stretched at every place by \(\sqrt{\Im z_{1,v}}\).
All nonzero bottom rows give rapid decay. With bottom row zero the
top rows form a full fixed lattice, the determinant vanishes, and
Poisson summation on this row gives \(R_1\) times a constant from
the zero frequency. All other frequencies decay rapidly. For the
second variable use the first column in place of the bottom row.
To justify this after integration, on a reduced third-variable chart
the finite weights are supported on a fixed lattice and periodic
modulo a sublattice. Split into its finitely many cosets. For third
height at most \(R_1^{1/4}\) the matrix scaling and its inverse there
cost at most a fixed multiple of \(R_1^{1/(8d)}\) per coordinate.
The stretched row and the dual row thus still grow by a positive
power, with polynomial prefactors absorbed by Schwartz decay. Beyond
that cutoff use rapid decay of the cusp form and polynomial growth.
This proves \eqref{eq:q9}, with uniformity on bounded sets of the other point.
In the third variable, pairing in both physical variables against
cusp forms gives rapid decay directly. In each chart the zero matrix
integrates to zero, and one can truncate both physical heights at
\(\mathcal P(y)^{1/4}\) by the same argument before estimating all
nonzero matrices.

By self-adjointness the left side of \eqref{eq:q8} is a good Hecke eigenfunction
with the eigenvalues of \(f\) in each physical variable. In any
cusp choose a totally positive prime generator \(\pi\equiv1\bmod
\mathfrak n\) (primes in the narrow principal ray class). Conjugate
the triangular list by the cusp matrix, choosing \(b\equiv0\bmod
\mathfrak n\) by CRT. It is still a full list by the row-line test.
The coefficient of \(R_1\) in \eqref{eq:q9} is multiplied by
\(q^{-1/2}(q+q/q)=q^{1/2}+q^{-1/2}\), since the first term
multiplies the height product by \(q\) and each of the other
\(q\) terms divides it by \(q\). A generic unitary unramified cuspidal local
factor has strictly smaller Hecke eigenvalue in absolute value
(the open complementary interval suffices). Thus \(a=0\).

We can now work in \(L^2\). Narrow class number one gives one
classical component of the adelic quotient at this level. The unit
signature map is onto and there are \(2^d\) unit square classes,
so every totally positive unit is a square. Thus the positive
stabilizer acts projectively by the indicated special-linear group,
and the choice of totally positive generator leaves the Hecke
operator unchanged.

The ray prime used above also excludes characters, whose eigenvalue
has absolute value \(q^{1/2}+q^{-1/2}\). On each Eisenstein family
a single unramified eigenvalue is a nonconstant trigonometric
function of the continuous parameter. Its level sets have measure
zero, so the continuous spectrum contributes no joint eigenvector.
In the cuspidal spectrum we use \emph{all} good primes. With trivial
central character the normalized eigenvalue \(\lambda_{\mathfrak p}\)
determines the local Hecke polynomial
\(1-\lambda_{\mathfrak p}X+X^2\). The spherical Hecke algebra of
\(\mathrm{SL}_2\) alone sees only even Satake polynomials and
would lose the sign of the linear coefficient. Strong multiplicity one for \(\mathrm{GL}_2/F\)
therefore identifies the representation of \(f\). At each finite
place Casselman's theorem \cite[Theorem~1, p.~302]{Ca} gives one
line at the exact conductor. The character in his transformation
law is trivial here, so this is the \(K_0\)-fixed line. At each
real place the rotation-fixed line is also one-dimensional.
Both classical parities are allowed.

The Hecke eigenvalues are real, so complex conjugation preserves
the joint line and we may take \(f\) real. Applying this uniqueness
first with \(z_2\) fixed, then with \(z_1\) fixed at a point where
\(f(z_1)\ne0\), gives the first identity in \eqref{eq:q8}.
Pairing instead against \(f(z_1)f(z_2)\) gives a multiple of
\(f(u)\) by the same argument. The integral with all three cusp
factors converges absolutely. Fubini and the probability norm of
\(f\) identify the two scalars.

\subsection{The size of the coefficient}\label{sec:q3.2}

The first Fourier mode in \eqref{eq:q7} isolates the determinant-one
matrices, precisely \(\Gamma_0(\mathfrak n)\). Unfolding the second
variable in the double pairing of Section~\ref{sec:q3.1}
gives \(2/V\) times the product of the spherical transforms.
The factor 2 is from \(\pm I\) in the \emph{full} matrix sum, once
globally. Indeed \(p(g_1^{-1}\gamma g_2)\) at each place is the
hyperbolic cosine of the distance from \(z_1\) to \(\gamma z_2\).
The matrices \(\gamma\) and \(-\gamma\) give equal summands,
whereas the area \(V\) uses the effective action. Unfolding over
\(\Gamma_0(\mathfrak n)/\{\pm I\}\) therefore leaves the indicated
factor of two, independent of the number of embeddings.

For one real place the Abel transform of \(y'\Phi(y'p,y')\) at
determinant one is
\[
 \sqrt{y'}G(y'\cosh r,y')
 =\frac{\sqrt{y'}}2\sum_\pm \exp(-2\pi y'\cosh(r\pm i\alpha)).
\]
Indeed \(p=\cosh r+e^r n^2/2\) with measure \(e^{r/2}dn\) in the
Abel integral. Substitute \eqref{eq:q6} and use
\(\int_0^u [v(u-v)]^{-1/2}dv=\pi\). Fourier transformation in \(r\)
and shifting within \(|\Im r|<\pi/2\) give
\(2\sqrt{y'}K_{it}(2\pi y')\cosh(\alpha t)\).
Thus, if the first coefficient of \(f\) is
\(b_f\prod_v\sqrt{y'_v}K_{it_v}(2\pi y'_v)\), then
\begin{equation}\label{eq:q10}
 c_f b_f=\frac{2}{V}\prod_v\bigl(2\cosh(\alpha_v t_v)\bigr).
\end{equation}
We compare both sides as functions of the positive \(y'_v\),
avoiding division at a zero of a Bessel function.

In particular, over \(\mathbb Q\) take \(f^{\mathrm{ar}}=2f/b_f\),
whose first Fourier term is \(2\sqrt y\,K_{it_f}(2\pi y)e(x)\).
Taking the probability inner product linear in its first argument
gives the diagonal identity
\[
 \frac{\langle\Theta(z,z;\cdot),f^{\mathrm{ar}}\rangle}
      {\|f^{\mathrm{ar}}\|_{2,\mathrm{prob}}^2}
 =\frac{b_fc_f}{2}|f(z)|^2
 =\frac{2\cosh(\alpha t_f)}{V}|f(z)|^2.
\]
For comparison, the coefficient in Steiner's arithmetic projection
\cite[Proposition~16, (5.5)]{St} is \(h(t_f)\cosh(\alpha t_f)/V\).
With \(h=1\) this reads \(\cosh(\alpha t_f)/V\). Our full
determinant-one sum, effective area \(V\) and first Fourier term
as above give \(2\cosh(\alpha t_f)/V\). The global factor of two
survives restriction to the diagonal and contributes an absolute
factor of four in Bessel's inequality.

The needed input is the upper bound
\(|b_f|\preceq\exp(\frac\pi2\sum_v|\Re t_v|)\).
Over \(\mathbb Q\) see \cite[Lemma~3.10]{S}, and at square-free Hilbert
level see \cite[(8.4)--(8.6)]{BHMM}. For real \(t_v\) in the
window, \(\cosh(\alpha_v t_v)\gg\exp(\pi|t_v|/2)\) since
\(|t_v|/T_v\le1\). For complementary parameters
\(\cos(\alpha_v\Im t_v)\) stays bounded away from zero. Thus
\eqref{eq:q10} gives \eqref{eq:q8} from this one-sided estimate.

For arbitrary Hilbert level we use the published normalization in
\cite[\S~3.1 and Lemma~3.6]{A}. In the principal class with finite
argument 1, take the Fourier index \(1/\delta\) for the unscaled
trace character. The different shifts each finite diagonal argument
to a unit and the normalized newvector has value 1 there. Lemma 3.6
bounds the remaining global constant by \((NB)^\varepsilon\). The real
normalization divides \(\sqrt{|x|}K_{it}(2\pi|x|)\) by
\(|\Gamma(1/2+it)\Gamma(1/2-it)|^{1/2}\) up to a fixed constant.
The reflection formula gives exactly the required upper bound,
including the complementary case. The adelic mass and the probability
mass on the one component differ at most by a fixed field convention.
This completes \eqref{eq:q8}.

\subsection{Bessel's inequality and the covering integral}\label{sec:q3.3}

Subtract \eqref{eq:q7} on the two diagonals at \(z,w\). In every third-variable
cusp the zero matrices cancel and the remaining sum decays rapidly
at fixed points by \eqref{eq:q5} and the Schwartz bound. Hence the difference
belongs to \(L^2\). Apply Bessel's inequality and \eqref{eq:q8}. After dividing
the difference sum in \eqref{eq:q3} by \(V\), it is bounded, up to
\((NB)^\varepsilon\), by a constant times the sum for the two points of
\begin{equation}\label{eq:q11}
 \sum_{\mathfrak l\mid\mathfrak n}\frac1\ell
 \int_{\mathcal Y_{\mathfrak l}}\sum_{n\in\mathfrak l^{-1}}
 \left|\sum_{\substack{0\ne X\in R(\mathfrak l)\\ \det X=n}}
 \xi(X)\prod_v\Phi_v(y'_v p_v,y'_v n_v)\right|^2\prod_v dy_v .
\end{equation}
One takes the largest integral among the charts for each divisor, \(|\xi(X)|=1\),
and \(p_v=p(g_v^{-1}X_v g_v)\) at the point under consideration.
Here \(\mathcal Y_{\mathfrak l}\) is the region of height
variables specified by \eqref{eq:q5}.

In \(x\) the squared difference is periodic modulo \(\mathfrak k_s\).
Its integral over a translation cell therefore equals the integral
over a cell for \(\mathfrak l\subset\mathfrak k_s\) divided by the
index \(m\). We make this change before separating the points or
taking absolute values of the coefficients. Orthogonality on the
larger cell enforces equal determinants in \(\mathfrak l^{-1}\).
The zero matrix has already been removed at both points. On
separating the points by the square inequality, the total factor
per divisor is at most
\[
       \varphi(\mathfrak m)\frac{\ell}{m}\frac1{\ell^2}
           \le\frac1\ell
\]
up to the fixed covolume of \(O\). The squared height prefactor
cancels the density \(\prod dy_v/y_v^2\), up to the fixed different.
This proves \eqref{eq:q11} without assuming a single Atkin--Lehner orbit.

\section{The conjugated ternary module}\label{sec:q4}

Once the trace is fixed, the determinant becomes a quadratic form
in three variables. Its isotropic lines account for the dependence
on the height. Fix the evaluation point \(z\) and put
\[
 K=\max(1,\sqrt N H(z)),\qquad C=\sqrt{N/\ell},\qquad
 \Delta=C^2\sqrt\ell.
\]
Take a totally positive generator \(l\) of \(\mathfrak l\) and a
generator \(n_*\) of \(\mathfrak n\). Work in the image \(\Lambda\)
of the trace-zero part of \(R(\mathfrak l)\) by conjugation as in
\eqref{eq:q11} and multiplication by \(\sqrt{l_v}\) at each place. All ranks,
lines and planes below are over \(F\) in the original module,
transported by the indicated real linear maps. A vector has size
\(|x|=\prod_v\|x_v\|\) in the triple coordinates. The same convention
applies to lengths of exterior products. Put
\[
 q(x)=a^2-|w|^2,\qquad [x,y]=a_x a_y-w_x\cdot w_y.
\]
For the lattice these give the embeddings of a single form over
\(F\). In module coordinates the matrix before conjugation is
\begin{equation}\label{eq:q12}
 \sqrt l\begin{pmatrix}j&k/l\\ n_* c/l&-j\end{pmatrix},
       \qquad q=-l j^2-(n_*/l)kc,\quad j,k,c\in O.
\end{equation}

The following estimates keep the level dependence explicit.

\begin{enumerate}
\item The covolume is \(\asymp_F\Delta\). The minimum size is
   \(\gg_F1/K\), and for nilpotents it is \(\gg_F C/K\).
   The exterior module has minimum size \(\gg_F C/K\).
\item For a primitive \(x\) let \(\mathfrak d_x\) be the ideal of
   \(2[x,\Lambda]\), and \(D_x=\mathrm N\mathfrak d_x\).
   Then \(\mathfrak d_x\mid(2)\mathfrak n\). The plane
   \(\Lambda\cap x^\perp\) for this form has covolume
   \(\asymp_F\Delta|x|/D_x\) in its product of real planes.
\item For \(\mathfrak e\mid(2)\mathfrak n\), \(E=\mathrm N\mathfrak e\),
   let \(\Lambda_{\mathfrak e}\) impose
   \(2[x,\Lambda]\subseteq\mathfrak e\). Its index is
   \(\gg_F E/\ell\) and its minimum size is \(\gg_F\sqrt E/K\).
   Keeping the loss \(\ell\) only on the full-volume term is useful.
\end{enumerate}

For the first assertions, conjugation preserves the trace-free volume.
Nonzero determinant gives a product lower bound by integrality.
An integral nonzero nilpotent has a primitive kernel column
\((r,s)^t\), and is a multiple of
\(M=\sigma E_{12}\sigma^{-1}\). Indeed the kernel line has a primitive
generator over the PID, and the matrix in the completed basis is a
strictly upper triangular integral matrix. In \(R\) its multiplier
lies in \(\mathfrak k_s\). The product size of the conjugate of
\(M\) is comparable to \(\mathcal P(r-sz)^2/\mathcal P(\Im z)\),
by the rank-one outer product. Thus a nonzero nilpotent in the
conjugate of \(R\) has size \(\gg1/H(z)\). Multiplication by
\(\sqrt l\) sends the matrices in \eqref{eq:q12} into \(R\), proving the
claimed nilpotent estimate. Commutators of \eqref{eq:q12} have diagonal
divisible by \(\mathfrak n/\mathfrak l\), integral upper entry
and lower entry in \(\mathfrak n\). Their determinant is divisible
by \(\mathfrak n/\mathfrak l\). Thus their nonzero size is
\(\gg C/K\), by integrality or the nilpotent estimate in \(R\).
The commutator is a fixed invertible map on the exterior square.
Every integral bivector in rank three over a PID is decomposable,
by completing its primitive dual row to a basis.

The pairing ideal is generated by \(2lj,(n_*/l)k,(n_*/l)c\).
Primitivity proves the asserted divisibility at each valuation.
The normal Jacobian of \(y\mapsto2[x,y]\) is \(2^d|x|\) and
its image lattice has covolume \(\asymp_F D_x\), proving the plane
formula. The condition on \(j\) alone gives index
\(E/\mathrm N(\mathfrak e,(2l))\gg_F E/\ell\).
For nonzero determinant use \(2q(x)\in\mathfrak e\).

For the remaining minimum estimate write a scaled nilpotent as
\(t M/\sqrt l\), with \(t\in\mathfrak k_s\), before conjugation.
Its size is \(\gg C\,|\mathrm N_{F/\mathbb Q}t|/(K\mathrm N\mathfrak k_s)\).
We verify
\begin{equation}\label{eq:q13}
 \mathrm N(2[x,\Lambda])\le
        C^2 |\mathrm N_{F/\mathbb Q}t|/\mathrm N\mathfrak k_s.
\end{equation}
At a prime write \(n=v(n_*),i=v(l),j'=v(s)\).
If \(2j'<n\), the generator \((n_*/l)c=-ts^2/l\) has valuation
\(v(t)+2j'-i=v(t)+n-i-v(\mathfrak k_s)\).
If \(2j'\ge n>0\), then \(r\) is a unit and the generator
\((n_*/l)k=(n_*/l)tr^2\) has the required valuation.
At primes outside the level one of \(r,s\) is a unit and the same
conclusion follows. This proves \eqref{eq:q13}. The quotient of norms on the
right apart from \(C^2\) is at least one. Thus the size is
\(\gg\sqrt E/K\) also for zero determinant. This argument retains
every power of \(2\).

The loss of \(\ell\) in the index estimate cannot simply be
dropped. At level \(p^{2a}\) with \(\ell=p^a\) over \(\mathbb Q\),
the form is \(-p^a(j^2+kc)\). Every pairing \(2[x,y]\) is
divisible by \(p^a\), so imposing this divisibility gives an
index of one. The identity \(\Delta^2=C^4\ell\) will absorb the
loss in the volume term.

\paragraph{Counting in product boxes.} In a centered orthogonal box with
local sides \(X_v\ge Y_v\ge Z_v\) write \(X,Y,Z\) for their respective
products. Then
\begin{equation}\label{eq:q14}
 \#(\Lambda\cap\mathrm{box})\ \ll_F 1+K X+K XY/C+XYZ/\Delta.
\end{equation}
For the nonzero count one can omit 1. On \(\Lambda_{\mathfrak e}\)
one may use \(KX/\sqrt E,K^2XY/E,\ell XYZ/(E\Delta)\) for the
three terms. More precisely the term corresponding to the rank
of the span alone suffices. For a rank-\(j\) span choose \(j\)
independent vectors from the box and multiply them by a fixed integral
basis of \(O\). The resulting \(dj\) independent real vectors lie
in a fixed enlargement. The usual successive-minima estimate in the
section now bounds the count by its volume divided by the covolume
of the saturated section lattice, with a field constant. The latter
is comparable to the product size of a primitive exterior generator,
by taking an \(O\)-basis and embedding it. For a lattice of minimum
product size \(b\), AM--GM gives real minimum \(\gg b^{1/d}\), hence
rank-\(j\) section covolume \(\gg b^j\) by packing. These observations
prove \eqref{eq:q14}, including its variants.

For planes we need a more precise consequence. Consider a centered
product box as above, with arbitrary labeled local sides. If a
rank-two subset has \(J\) elements and primitive exterior normal
\(n\), then
\begin{equation}\label{eq:q15}
 \prod_v\max_{1\le i\le3}\frac{|n_{i,v}|}
    {\prod_{j\ne i}b_{j,v}}
       \ll_F 1/J,
\end{equation}
where \(b_{1,v},b_{2,v},b_{3,v}\) denote the local sides.
In each real plane project its section onto the coordinate plane
omitting \(i\). The projected area is the original area times
\(|n_{i,v}|/\|n_v\|\). Use the smallest resulting upper bound at each
place, multiply, and divide by the section covolume. The rank-one
version uses the largest absolute coordinate divided by its side.
A primitive generator is defined up to a unit. Dirichlet's theorem
lets us distribute any such product upper bound across embeddings
in arbitrary positive proportions with the given product, up to
field constants. This applies also to primitive exterior generators.

\section{Near-orthogonal projections at several real places}\label{sec:q5}

A short projection at one real place may occur together with a long
thin box at another. Discarding all angular conditions in this
situation would lose a power. We keep the angular restriction at
each place where it is effective and bound the sum of squared
sector populations over the product of places.

For the count in \eqref{eq:q11}, at each place let
\(A_v>0,\ M_v\ge1,\ M_v^{-2}\le s_v\le1\). Put
\[
 A=\prod A_v,\quad M=\prod M_v,\quad S=\prod s_v,\quad
 A/C\ll_F M,\qquad A\gg_F 1/K .
\]
Let \((t_v,r_{0v})=(1,s_v)\) or \((s_v,1)\), independently at each
place. Write \(t_0=\prod t_v,\ \sigma_0=\prod r_{0v}\), so
\(t_0\sigma_0=S\). In Sections~\ref{sec:q5}--\ref{sec:q6} the symbols \(t_v\) denote side lengths. Consider \(u,v'\in\Lambda\) in the same box
\begin{equation}\label{eq:q16}
 |a|\ll t_v A_v,\qquad |w|\ll r_{0v} A_v
                 \qquad\text{at each place }v.
\end{equation}
Suppose at each place
\begin{equation}\label{eq:q17}
 |w_u\cdot w_{v'}|\ll U_v s_v A_v^2/M_v^2,\qquad U_v\ge1.
\end{equation}
Our near-orthogonality estimate is
\begin{equation}\label{eq:q18}
 \#\{(u,v')\}\preceq K^2 A^2 S M^2 \prod_v U_v .
\end{equation}
Here and in Section~\ref{sec:q6} the loss is an arbitrarily small power of
\(2+N+K+A+M+\prod U_v\). In particular \(S M^2\ge1\).

For now both vectors are nonzero. At each place bin the projection
lengths at dyadic radii \(r A_v,r' A_v\), with a bottom bin of
radius \(A_v/M_v\), including zero. Enlarge a smaller upper endpoint
to that radius for this argument. Suppress subscripts in local
formulas, writing \(m_1=M_v\), \(s=s_v\), \(t=t_v\).
All side comparisons allow fixed constants. Call a place active
if neither radius is in the bottom bin. At active places divide
both circles into sectors of width comparable to
\[
               \xi=s/(m_1^2 r r')\le1 .
\]
At every other place put \(\xi=1\) and take one sector. At an active
place the cosine condition gives \(O(1+U_v)\) choices of a partner on
either side. Thus the product sectors have a bipartite graph of
maximum degree \(\ll_F\prod U_v\). Greedy edge coloring reduces to
this many matchings. We bound one matching in fixed annuli.

For the first side put
\[
 D_r=\max(t,r),\qquad
 B_r=\max(D_r,m_1 D_r r,m_1^2 t r^2),\qquad
 E_r=\begin{cases}s m_1^2&\text{active},\\ B_r^2&\text{otherwise}.
 \end{cases}
\]
Use the analogous symbols with \(r'\) on the other side. By \eqref{eq:q14}
the total population of a side divided by \(A\) is
\(\ll K\prod B_r\), since \(A^2/\Delta\le (A/C)^2\).
At an inactive place
\begin{equation}\label{eq:q19}
 B_r B_{r'}\ll s m_1^2.
\end{equation}
Indeed for \(t=1\) the small side has bounded \(B_r\), and the
other has \(r'\ll\max(s,1/m_1)\). For \(t=s\) the small side has
\(B_r\ll s+1/m_1\), the other \(B_{r'}\ll m_1+s m_1^2\).
These prove \eqref{eq:q19} since \(s m_1^2\ge1\).

\paragraph{\texorpdfstring{F\kern0.04em u}{Fu}ll rank.} A sector lies in a box with local sides
\(A_v(t,r,r\xi)\) on the axis, central projection direction \(e\)
and perpendicular direction. For rank three its population \(J\)
satisfies \(J/A\ll\prod(m_1^2 t r^2\xi)\). At an active place
\(B_{r'}\ll m_1^2 r'\), so
\((m_1^2 t r^2\xi) B_{r'}\ll s m_1^2\). At inactive places use
\eqref{eq:q19}. Multiplying the maximum by the total on the other side
settles all matches with a rank-three vertex.

For the remaining matches we prove, separately on each side,
\begin{equation}\label{eq:q20}
 \sum_{\mathrm{rank}\le2}(J/A)^2
                          \preceq K^2\prod E_r .
\end{equation}
Cauchy--Schwarz and \eqref{eq:q19} then suffice.

\paragraph{Rank one.} At \(J\asymp j\), the rank-one version of \eqref{eq:q15}
gives a primitive generator in the entire annulus box shrunk by
\(j^{1/d}\) at each place after unit balancing. Its line occupies
boundedly many sectors, since only active projections need directions
and signs have bounded multiplicity. Also \(j\ll K A\prod D_r\).
By \eqref{eq:q14} the squared contribution at this scale is bounded by a
constant times
\[
 \frac{j^2}{A^2}+\frac{Kj}A\prod D_r+
 \frac K C\prod(D_r r) +\frac{A}{j\Delta}\prod(t r^2) .
\]
The first three terms are each \(\ll K^2\prod D_r^2\). For the last use \(A/\Delta\ll M\).
Locally \(D_r^2\ll E_r\) and \(m_1 t r^2\ll E_r\), the latter
following at inactive places from
\[
 B_r^2 \ge (m_1 D_r r) D_r \ge m_1 t r^2 ,
\]
since \(D_r=\max(t,r)\).
This proves \eqref{eq:q20} for lines.

\paragraph{Rank two.} Fix \(J/A\asymp k\). Identify the exterior lattice
with normals by cross product and divide it at all places by
\(C^{1/d}\). Its minimum product size is \(\gg1/K\). By \eqref{eq:q15} and
unit balancing, every occupied plane has a primitive normal with
\begin{equation}\label{eq:q21}
 |n_a|\ll m_1 r^2\xi/k_v,\quad
 |n_w|\ll m_1 t r/k_v,\quad
 |n_w\cdot e|\ll m_1 t r\xi/k_v,\qquad \prod k_v=k .
\end{equation}
Indeed the product of the ratios in \eqref{eq:q15} after dividing by the
local shapes in \eqref{eq:q21}, before the \(k_v\), is
\(\ll A^2/(C J M)\ll1/k\). One can fix \(k_v=k^{1/d}\)
for all these choices.

Bin \(|n_w|\) at scales \(m_1 t r z_0/k_v\),
\(\xi\le z_0\le1\), with a bottom bin at \(\xi\).
A fixed normal serves \(O_F(\prod z_0^{-1})\) sectors by the
last projection bound in \eqref{eq:q21}, including the bottom bin.
Put \(P=m_1 r^2\xi,\ Q=m_1 t r z_0\) locally.
The normal box has sides \((P,Q,Q)/k_v\).
If its nonzero normals span rank one, there are only boundedly
many primitive normal lines up to units, in fact just one. Its existence requires \(k\ll K\prod\max(P,Q)\).
If the span has rank two or three apply the section count following
\eqref{eq:q14} with minimum \(\gg1/K\). The three possible bounds for the
squared contribution, respectively, are
\begin{equation}\label{eq:q22}
 K^2\prod\frac{\max(P,Q)^2}{z_0},\qquad
 K^2\prod\frac{Q\max(P,Q)}{z_0},\qquad
 \frac{K^3}{k}\prod\frac{P Q^2}{z_0}.
\end{equation}
Counting all normal vectors in the latter two bounds only enlarges
the answer. Independently the total population gives the bound
\(Kk\prod B_r\) at this scale. Take its geometric mean with the
last bound in \eqref{eq:q22}.

It remains to check just two local inequalities,
\begin{equation}\label{eq:q23}
 \frac{\max(P,Q)^2}{z_0}\ll E_r,\qquad
       (m_1^3 r^4\xi t^2 z_0 B_r)^{1/2}\ll E_r .
\end{equation}
At active places \(\xi\le s/(m_1 r)\),
\(B_r\ll m_1^2\), \(t r\ll s\), \(r\ll1\).
Use \(\xi^2/z_0\le\xi\) and \(z_0\le1\) for the first. For the
second the left side is at most a constant times
\(m_1^2 r^{3/2} t\sqrt s\ll m_1^2s\).
At inactive places \(\xi=z_0=1\), \(\max(P,Q)\le B_r\) and
\(m_1^3 r^4 t^2\le(m_1 D_r r)^3\le B_r^3\).
This proves \eqref{eq:q23}, hence \eqref{eq:q20}. All bins used so far have logarithmically
many scales, since the nonempty counts start at 1, the total is
polynomially bounded, and \(\xi\gg m_1^{-4}\).
If one vector vanishes, \eqref{eq:q14} bounds the other side by
\(\ll K A(1+A/C+SM^2)\). The middle term is
\(\ll K^2 A^2\) since \(C,K\ge1\).
The others are absorbed using \(KA\gg1\).
This proves \eqref{eq:q18}.

\section{Equal traces and the shell count}\label{sec:q6}

For unequal squared traces, factorization costs only a divisor
bound. Equal squared traces leave one trace free, and we must
recover its cost from orthogonality. For vectors satisfying
\eqref{eq:q16}, \([u,v']=0\) and \eqref{eq:q17}, we need
\begin{equation}\label{eq:q24}
 \#\{(u,v')\}\preceq K^2 A
       (1+\sigma_0 M^2+ h M^4),\qquad
 h=\prod_v h_v,\quad h_v=U_v s_v/M_v^2.
\end{equation}
For a zero vector use \eqref{eq:q14} on the other. Its area term is at most
\(\ll K A\sigma_0 A/C\) since the two largest local sides
have product at most \(A_v^2 r_{0v}\). Orthogonality gives
\(|a_u a_{v'}|\ll h_v A_v^2\) locally.

\paragraph{When the partners span the plane.} Write \(u=i x\) with \(x\)
a primitive generator of its line, fixed up to one choice of unit,
and \(i\in O\setminus\{0\}\). Fix the dyadic local sizes
\(\|u_v\|\asymp U'_v\) and a dyadic product size \(|x|\asymp X\).
Put \(U'=\prod U'_v\). Then \(X\ll U'\ll A\).
Bin the axial and projected lengths as proportions \(p_v,r_v\)
of \(U'_v\). Use a bottom bin for \(p_v\) at \(\min(1,h_v)\),
put
\[
               q_v=\min(1,h_v A_v/(p_v U'_v)),
\]
and use a bottom bin for \(r_v\) at \(q_v\). In the bottom bins
only the upper size bounds are imposed. Write \(p,r,q_0\) for
the products of these proportions. The allowable partners in the
plane have \(|a_{v'}|\ll q_v A_v\) at each place. The local
gradient of the axial coordinate on the plane has length
\(\|w_u\|/\|u\|\), so its local area is at most
\[
          \ll A_v^2\min(r_{0v},q_v/r_v).
\]
The first bound is the largest two-side product, and the second
uses the width of the strip, with the unrestricted bound in the
bottom projection bin. Thus the product area is
\(\ll A^2\min(\sigma_0,q_0/r)\).

Fix the ideal \(\mathfrak d_x\) and write \(E=D_x\).
Balance each primitive generator by units so its local sizes
are comparable to \(U'_v(X/U')^{1/d}\). Its coordinate restrictions
are preserved proportionally. By Section~\ref{sec:q4} and \(X\gg\sqrt E/K\), the number
of primitive directions is at most
\[
   \ll \frac{X^2}E
       \left(K^2+\frac{\ell X p r^2}{\Delta}\right).
\]
Indeed the largest local side is bounded by the full local size,
and the volume term uses the axial and both projected restrictions.
There are \(O_F(U'/X)\) choices of the multiplier, by counting
integers in a product box. In general an axis-parallel box of
volume \(V_0\) meets a translate of an ideal \(\mathfrak a\)
in \(O_F(1+V_0/\mathrm N\mathfrak a)\) points, by dividing a side
and using the norm of any nonzero difference.

When the possible partners span the plane, the section estimate
and the plane covolume give at most
\(\ll A^2\min(\sigma_0,q_0/r)E/(\Delta X)\) of them. Multiplication
bounds the contribution by
\[
 \ll \frac{U'A^2}{\Delta}
   \left(K^2\sigma_0+\frac{\ell X p r q_0}{\Delta}\right)
 \ll \frac{A^3}{\Delta}
   \left(K^2\sigma_0+\frac{\ell h A}{\Delta}\right).
\]
Here \(X p q_0\ll h A\). The first term satisfies \eqref{eq:q24}.
For the second term use \(\Delta^2=C^4\ell\) and \(1/A\ll K\).
The divisors of \((2)\mathfrak n\) cost \(O_{F,\varepsilon}(N^\varepsilon)\).
The positive local sizes have only logarithmically many bins, since
their product has a lower bound \(\gg1/K\) and each has a fixed
upper multiple of \(A_v\). The proportions have the indicated bottom
bins, or can be stopped at 1 when a restriction is vacuous.
The same proof applies if the roles of the two vectors are reversed.

\paragraph{The matching of lines.} A line with two distinct partners
falls under the preceding plane count. To make this test uniform
in the presence of units, choose a balanced primitive generator for each line
(local sizes comparable to the \(d\)-th root of its product size).
Bin all absolute values of both multipliers dyadically at all
places. There are logarithmically many bins in each coordinate
because the product is at least 1 and the local upper bounds are
\(\ll A_v/X^{1/d}\) on the first side and similarly on the other.
In each block impose the box and product restrictions on the
generators with the \emph{lower endpoints} as local multipliers.
Orthogonality is unchanged. This enlarges the set of direction
pairs. Retain only lines with an actual multiplier in its block.
All combinations of their block multipliers satisfy the restrictions
up to fixed factors. Thus if a vertex has two distinct partner
lines, the plane estimate just proved, with enlarged constants,
counts its pairs. The remaining graph is a matching.

For primitive sizes \(X\le Y_0\) there are
\(\ll 1+K X^2/C+X^3/\Delta\) matches, by balancing generators
and using \eqref{eq:q14} in ranks at least two, with just one line in rank
one. The bound \(XY_0\gg C/K^2\) follows from the exterior minimum for
distinct lines and the nilpotent minimum for the same orthogonal line.
Locally when \(r_{0v}=s_v\), the equality
\(a_u a_{v'}=w_u\cdot w_{v'}\) forces one axial coordinate to be
\(O(s_v A_v)\), so the product of the two lengths is
\(O(s_v A_v^2)\). Else use \(O(A_v^2)\). Including the available
multipliers in the block therefore costs
\[
 \ll \frac{\sigma_0 A^2}{X Y_0}
       (1+K X^2/C+X^3/\Delta)
 \ll K^2\sigma_0 A(M+M^2).
\]
The opposite ordering gives the same bound. This proves \eqref{eq:q24}.

We now apply the two vector estimates to a shell of matrices.
Suppose both nonzero matrices
in \eqref{eq:q11} satisfy \(p_{iv}\asymp L_v^2\), equal determinants, and
\[
 |D_{1v}-D_{2v}|\ll h_v L_v^4,
\]
with the same choice at each place of either
\(|w_i|\ll s_v L_v\) or \((a_i^2+d_{0,i}^2)^{1/2}\ll s_v L_v\).
Set \(A_v=\sqrt{l_v}L_v\), \(L=\prod L_v\), so \(A=\sqrt\ell L\).
The nonempty shell has \(A\gg1/K\) by integral trace or the
minimum for twice the trace-free part. The pair count is
\begin{equation}\label{eq:q25}
 \#\{\text{pairs}\}\preceq K^2 A^2 S M^2\prod_v U_v.
\end{equation}
Indeed take \(x_i=2\sqrt l(a_i,w_i)\in\Lambda\),
\(u=x_1+x_2,\ v'=x_1-x_2\). The identity
\(p_i=\tau_i+2|w_i|^2\) together with \(p_1+p_2\asymp L_v^2\)
gives \eqref{eq:q17}. Indeed at each place
\[
 D_1-D_2=2(p_1+p_2)(|w_1|^2-|w_2|^2),\qquad
 w_u\cdot w_{v'}=4l_v(|w_1|^2-|w_2|^2).
\]
The traces \(d_i=2d_{0,i}\in O\) satisfy
\[
              l(d_2^2-d_1^2)=q(x_1)-q(x_2)=[u,v'] .
\]
For a nonzero right side the number of possibilities is
\(\preceq1\), by ideal factorization and counting unit multiples
of \(d_2\pm d_1\) in the local boxes. The norm to be factored is
\(\ll L^2\), and the unit count is logarithmic by the product
lower bound. At zero there are \(O_F(1+L t_0)\) possibilities.
Use \eqref{eq:q18} for the constant cost and \eqref{eq:q24} for the extra cost, using
\(L\le A,\ t_0\sigma_0=S,\ S M^2\ge1\) and
\(h M^4=S M^2\prod U_v\). No nonsingularity of the matrices was
required.

\section{The oscillatory integral and summation}\label{sec:q7}

We give the real estimate since a pointwise bound for \eqref{eq:q6} without
the phase loses a spectral power. In a local box \(y'_v\asymp Y_v\),
\(p\asymp L_v^2\) write \(Z_v=Y_v L_v^2\), suppress the place, and
put \(r=\sqrt D/p\), \(z'=y'p\). If \(Z\ge1\), bin
\(s\asymp\max(r,Z^{-1})\) dyadically in \([Z^{-1},1]\).
For \(Z<1\) take \(s=1\). Then
\begin{equation}\label{eq:q26}
 \begin{gathered}
 \Phi(y'p,y'\tau)=\sum_\pm e^{\pm i b_* y'\sqrt D} b_\pm(y'),\\
 |(y'\partial_{y'})^j b_\pm|\ll_{j,H_0}
                  s^{-1/2}(1+Z/T_v)^{-H_0}.
 \end{gathered}
\end{equation}
All shell assignments can be made independent of \(y'\) within
the fixed box.

In \eqref{eq:q6} substitute \(1+u/z'=W=\sqrt{1+2r v+v^2}\), so the phase
argument before multiplication by \(b_*\) is \(z'(r+v)\).
Apart from a fixed scalar, the transformed integral is
\[
 \sqrt{z'}\int_0^\infty\frac{e^{-c_*z'W}}{\sqrt{W-1}}
 \left[c_*\frac{r+v}{W}\cos(b_*z'(r+v))
             + b_*\sin(b_*z'(r+v))\right]dv .
\]
Use a smooth partition into \(v\asymp V_0\). There
\(W\asymp1+V_0\) and \(W-1=v(2r+v)/(W+1)\), with the
corresponding bounds for fixed logarithmic derivatives. For
\(V_0\ge1/Z\) extract the two phases, integrate by parts against
\(e^{\pm i b_* z' v}\), and use the exponential to absorb derivatives
of the damping. With \(J+j\) integrations the bound for the
\(j\)-th logarithmic derivative of each remaining term is
\[
 \ll (1+Z/T_v)^{-H_0}\sqrt{Z V_0}
             \sqrt{(1+V_0)/(r+V_0)}(Z V_0)^{-J}.
\]
This sums to \eqref{eq:q26}. Below \(1/Z\) omit the last factor if \(Zr\ge1\).
If \(Zr<1\) keep the signs together there. For \(V_0\le1\) the
bracket and its logarithmic height derivatives are
\(O_j((c_*+Z)(r+V_0))\) by the sine zero. The resulting bound,
apart from damping, is
\(\ll\sqrt{Z V_0}\sqrt{r+V_0}(c_*+Z)\). Its sum is
\(O(\sqrt Z)\) for \(Z\ge1\), and \(O(1)\) otherwise.
For \(1<V_0<1/Z\) sum \(O(\sqrt{Z V_0})\).
The combined terms can be assigned to one sign since the removed
phase has bounded logarithmic derivatives when \(Zr<1\).
This includes the locus \(D=0\).

In \eqref{eq:q11} use nonnegative smooth dyadic majorants on height boxes
meeting \eqref{eq:q5}. Thus \(\prod Y_v\gg_F\ell^2/N\).
Inside the square separate the shells, signs, local \(s_v\) bins
and the thin-side alternatives of Section~\ref{sec:q6} by Cauchy--Schwarz.
The latter follow from \(D=4(a^2+d_0^2)|w|^2\). For a pair,
integration by parts in each \(y_v\) after expanding gives
\[
 \ll \prod_v \frac{Y_v}{s_v}(1+Z_v/T_v)^{-H_0}
     (1+Y_v|\sqrt{D_{1v}}-\sqrt{D_{2v}}|)^{-J}.
\]
Sort the last parenthesis before taking the power at dyadic scales
\(U_v\ge1\). Take \(M_v^2=\max(1,Z_v)\). When \(Z_v\ge1\), multiply
the difference of roots by their sum \(\ll s_v L_v^2\). When
\(Z_v<1\) use the trivial \(D\ll L_v^4\).
This gives precisely the \(h_v\) of Section~\ref{sec:q6}. Also
\[
              (A/C)^2=\ell^2 L^2/N\ll\prod_v Z_v\le M^2 .
\]
Using \eqref{eq:q25} including the prefactor \(1/\ell\) of \eqref{eq:q11} costs
\begin{equation}\label{eq:q27}
 \preceq K^2\prod_v
 Z_v\max(1,Z_v)(1+Z_v/T_v)^{-H_0}U_v^{1-J}.
\end{equation}
In particular no product of losses from very unequal local
frequencies remains.

For clarity, set \(Z_*=\prod_v Z_v\). Then
\(Z_*\gg\ell/(NK^2)\) and
\(\prod Y_v\ll Z_*\ell K^2\), since \(A\gg1/K\).
For fixed dyadic \(Z_v\), \eqref{eq:q5} gives only logarithmically many
choices for the common height scale. All local \(Y_v\) are
comparable to its \(d\)-th root up to field constants, determining
the \(L_v\) within fixed factors. The \(s_v\) choices are logarithmic.
One can use summable Cauchy weights
\(\prod_v (1+|\log L_v|)^{-2}\) in the unbounded shell sum.
The inverse weights and bin counts cost powers of logarithms of
\(2+NK+\prod_v\max(1,Z_v)\), since the lower product bound controls
the small \(Z_v\) as well. All divisor and counting losses are
absorbed into arbitrarily small powers of this quantity times
\(\prod U_v\). With \(H_0=10, J=4\), the geometric sums in \eqref{eq:q27}
are \(\ll_{F,\varepsilon} K^2 (NBK)^\varepsilon B^2\).
The divisor sum costs \(N^{o(1)}\). Since \(V\ll_{F,\varepsilon}N^{1+\varepsilon}\), this proves
the difference bounds in \eqref{eq:q2} and \eqref{eq:q3} with \(H\) for heights bounded
by any fixed power of \(NB\). Section~\ref{sec:q8} removes the height
from the epsilon loss and proves the effective-height refinement.

\section{The Fourier estimate at an arbitrary evaluation cusp}\label{sec:q8}

The divisor in the theta integral came from the cusp of integration.
We now expand \(f\) at a cusp of the evaluation point \(z\). A
full-period second moment at each bad place will give uniformity
in both the prime and its exponent.
For the spectral parameters of one form take
\(T_v=3+|t_{f,v}|\), \(B=\prod_v T_v\). Put
\[
 \mathfrak d_s=(\mathfrak c,\mathfrak n/\mathfrak c),\quad
 D_s=\mathrm N\mathfrak d_s\le N_0=\prod_{\mathfrak p^n\parallel\mathfrak n}
                        (\mathrm N\mathfrak p)^{\lfloor n/2\rfloor}
                        \le\sqrt N .
\]
For a chart \(\sigma\) let \(Y_s=\mathcal P(\Im\sigma^{-1}z)/
\mathrm N\mathfrak k_s\). We prove for \(Y_s\ge N^{-1/2}\)
\begin{equation}\label{eq:q28}
 |f(z)|\preceq (B/Y_s)^{1/2}+D_s^{1/2}B^{1/6}.
\end{equation}
This uses the actual newvector. The cusp width controls the Fourier
spacing and \(\mathfrak d_s\) controls variation in units. For example,
at level \(p^{2a}\) and denominator \(p^a\) the former is 1 and the
latter is \(p^a\).

\subsection{Local coordinates}\label{sec:q8.1}

At a prime \(\mathfrak p\mid\mathfrak n\) work over the local
field with valuation \(v\). Write \(n=v(\mathfrak n),\ j=\min(v(s),n)\),
\(k=(n-2j)_+,\ b=\min(j,n-j)\). Put \(a(x)=\operatorname{diag}(x,1)\)
and \(\kappa=\sigma^{-1}\) at this place. Let \(W\) be the newform
in the Whittaker model normalized by \(W(1)=1\), with additive
conductor the integer ring. Trivial central character gives right
\(K_0(\mathfrak p^n)\) invariance.

The support of \(W(a(x)\kappa)\) has \(v(x)\ge-k\), because
\(\kappa^{-1}n(u)\kappa\) fixes the newvector for
\(u\in\mathfrak p^k\). Also its absolute value as a function of
the unit part of \(x\) is constant modulo \(\mathfrak p^b\).
To verify this, write the bottom row
of \(\kappa\) as \((c,d)\) and top left as \(a_0\).
For a unit \(e_0\equiv1\bmod\mathfrak p^b\) the lower left entry of
\(\kappa^{-1}n(u)a(e_0)\kappa\) is
\[
                        a_0c(1-e_0)-u c^2 .
\]
The other entries are integral for integral \(u\).
Since \(v(c)+b\ge\min(2v(c),n)\), an integral \(u\) makes
this lower left zero modulo \(\mathfrak p^n\). The left translation
by \(n(u)\) changes only a phase after multiplication by \(a(x)\).
At \(c=0\) take \(u=0\). Finally the invariant Kirillov norm gives
\begin{equation}\label{eq:q29}
 \int_{O_{\mathfrak p}^\times}|W(a(\varpi^h e_0)\kappa)|^2
                   d^\times e_0\le 2\qquad(h\in\mathbb Z),
\end{equation}
since the full multiplicative integral is unchanged by translation
and the newvector norm squared is at most 2 \cite[Definition~2.15 and Lemma~2.16]{S0}. Units have mass 1. Nothing here assumes a
pointwise Lindel\"of estimate for a ramified Whittaker vector.

Equivalently one may balance simultaneously by translating the
newvector by \(a(Q)\) at every bad place, with
\(v(Q)=\lceil n/2\rceil\) and \((Q)=\prod\mathfrak p^{\lceil n/2\rceil}\).
The conjugated stabilizer has upper and lower off-diagonal ideals
\(\mathfrak p^{\lceil n/2\rceil},\mathfrak p^{\lfloor n/2\rfloor}\).
At the original point insert \(a(Q)^{-1}\) at the finite places
to undo the translation, then multiply on the left by the \(F\)-rational
matrix \(a(Q)\), taking \(Q\) totally positive.
The finite data are integral and invertible, and full-level reduction
of \(Qz\) supplies the compact factors at every prime simultaneously.
For related balancing arguments see \cite{S,WP}. Working back in the chart
\(\sigma\) retains the smaller modulus \(\mathfrak d_s\). The direct
proof above avoids any constant depending on a fixed prime.

\subsection{Short boxes and the archimedean transition}\label{sec:q8.2}

Choose a positive generator \(k_*\) of \(\mathfrak k_s\).
At \(\sigma^{-1}z\) the finite components of the original form
are \(\sigma^{-1}\) by left rational invariance. The support just
proved and the global Whittaker expansion \cite[(22)--(23)]{S}, \cite[\S~3.1]{A}
give the following absolute majorant for the standard trace
character with its different shift.
\begin{equation}\label{eq:q30}
 \begin{gathered}
 |f(z)|\preceq
 \sum_{m\in O\setminus\{0\}}
   \frac{|\lambda(\mathfrak a)|}{\sqrt{\mathrm N\mathfrak a}}
   W_{\mathrm{bad}}(m) \prod_v |V_v(m_v y_v^*)|,\\
 (m)=\mathfrak b\mathfrak a,\qquad
 \mathfrak b\mid\mathfrak n^\infty,\qquad
 (\mathfrak a,\mathfrak n)=1.
 \end{gathered}
\end{equation}
Here \(y_v^*=\Im(\sigma^{-1}z)_v/(\delta_v k_{*,v})\) has
product \(\asymp_F Y_s\). The frequency in \(F\) is
\(m/(\delta k_*)\). At the good places its shifted valuation is
\(v(m)\). At a bad place it is \(v(m)-k\), with a fixed unit
factor. The product of the absolute local Whittaker values there
is \(W_{\mathrm{bad}}(m)\). Here \(V_v\) denotes the normalized
real Whittaker function of Section~\ref{sec:q3.2}, and the unramified
coefficients \(\lambda\) are in unitary normalization. The constant in \eqref{eq:q30} was estimated
in Section~\ref{sec:q3.2}.

Fix \(\mathfrak b=(b_*)\), and write \(m=b_* u\). For a translated
rectangular box of side product \(V_0\) in the \(m\) coordinates,
\eqref{eq:q29} gives
\begin{equation}\label{eq:q31}
 \sum_{m\ \mathrm{in\ box},\ (u,\mathfrak n)=1} W_{\mathrm{bad}}(m)^2
   \ll_F 2^{\omega(\mathfrak n)}
               (V_0/\mathrm N\mathfrak b+D_s).
\end{equation}
For \(u\) in a fixed invertible class modulo \(\mathfrak d_s\)
the weight is constant. Differences of the corresponding \(m\)
lie in \(\mathfrak b\mathfrak d_s\), so the count is
\(\ll_F 1+V_0/(\mathrm N\mathfrak b\, D_s)\).
At primes of exponent zero in \(\mathfrak d_s\) we drop the unit
condition only when counting.
Summing the constant squared values over the invertible classes
is bounded by \(2^{\omega(\mathfrak n)}\varphi(\mathfrak d_s)\)
by CRT. This proves \eqref{eq:q31} even for boxes much shorter than a period.
The additive \(D_s\) matters here. An abstract weight of mean
one on invertible classes can put its entire mass
\(\varphi(\mathfrak d_s)\) on a single class. A period average
alone therefore cannot bound a short sum by its length.

The other input to Cauchy--Schwarz is the estimate
\begin{equation}\label{eq:q32}
 \sum_{\substack{\mathrm N\mathfrak a\le X\\
                  (\mathfrak a,\mathfrak n)=1}}
     |\lambda(\mathfrak a)|^2\ll_{F,\varepsilon} X(NBX)^\varepsilon
            \quad(X\ge1).
\end{equation}
Over \(\mathbb Q\) this is \cite[Lemma~3.10]{S}. For general \(F\)
write \(\lambda_A\) for Assing's Hecke eigenvalues. At
\(\mathfrak p\nmid\mathfrak n\), with \(q=\mathrm N\mathfrak p\)
and uniformizer \(\varpi\), the local calculation in
\cite[proof of Lemma~3.3, p.~1576]{A} gives
\(\lambda_A(\mathfrak p^k)=q^k W_{\mathfrak p}(a(\varpi^k))
=q^{k/2}\lambda(\mathfrak p^k)\).
We use the correction in \cite[\S~2]{AE} to Lemma~3.3 and
the corresponding formula on p.~1585. By multiplicativity,
\(\lambda_A(\mathfrak a)=\sqrt{\mathrm N\mathfrak a}\lambda(\mathfrak a)\)
for \((\mathfrak a,\mathfrak n)=1\). Only these ideals occur in
\(S_{\mathrm{ur}}(X)\), so its summand is
\(|\lambda_A(\mathfrak a)|^4/(\mathrm N\mathfrak a)^2
=|\lambda(\mathfrak a)|^4\). The estimate
\(S_{\mathrm{ur}}(X)\ll_{F,\varepsilon}X(NBX)^\varepsilon\)
of \cite[p.~1585]{A} and the bound \(O_F(X)\) for the number of
ideals of norm at most \(X\) give \eqref{eq:q32} by Cauchy--Schwarz.
For the Rankin--Selberg argument at square-free level see
\cite[(8.9)]{BHMM}.

At real places use the normalized Bessel bound \cite[(8.5)]{BHMM}.
In the range \(|x|\ll T_v\), split into \(O(\log(2T_v))\) intervals
of length \(O(T_v\eta_v)\), with
\(T_v^{-2/3}\le\eta_v\le1\), on which
\(|V_v(x)|^2\ll\eta_v^{-1/2}\).
These are the dyadic distances from \(2\pi |x|=|\Re t_{f,v}|\)
divided by \(T_v\), stopped at the transition scale. For bounded
parameters a fixed splitting suffices. Beyond a fixed multiple of
\(T_v\) use dyadic intervals \(|x|\asymp R_v T_v\) with exponential
decay. In the first range the product box in \(m\) has volume
\(\ll_F (B/Y_s)\prod\eta_v\).
Consequently \eqref{eq:q31} bounds the squared sum of the bad and real
factors, for fixed \(\mathfrak b\) and one such box, by
\begin{equation}\label{eq:q33}
 \preceq B/(Y_s\mathrm N\mathfrak b)+D_s B^{1/3}.
\end{equation}
For the other factor in \eqref{eq:q30}, the norm of \((m)\) is
\(\ll_F B/Y_s\). Each fixed principal ideal has only
\(O_F((1+\log^+(c_F B/Y_s))^{d-1})\) generators in these outer
boxes. Indeed the log absolute values of its generators lie on a
translate of the unit lattice with a coordinatewise upper bound
and a fixed sum. Apply \eqref{eq:q32} by dyadic summation with the denominator
\(\mathrm N\mathfrak a\). The resulting sum of squares is
\(\preceq1\) for \(Y_s\ge N^{-1/2}\).
The number of bad ideals of norm at most \(X\) is
\(\ll_{F,\varepsilon} (NX)^\varepsilon\), by applying Rankin's trick
to \(\prod_{\mathfrak p\mid\mathfrak n}(1-(\mathrm N\mathfrak p)^{-\varepsilon})^{-1}\)
and absorbing the product into \(N^\varepsilon\) up to a constant.
Thus summing the Cauchy bounds gives \eqref{eq:q28}. In tail boxes multiply
the outer volume and ideal norm cutoff by \(\prod R_v\) over
the tail places, taking \(\eta_v=1\) there. Exponential decay
absorbs all such powers. In particular if \(Y_s\gg_F B\), a
nonempty box requires \(\prod R_v\gg_F Y_s/B\), since
\(\mathrm N(m)\ge1\). We obtain for every \(J>0\)
\begin{equation}\label{eq:q34}
 |f(z)|\ll_{F,J}(NB)^2(1+Y_s/B)^{-J}
                   \quad(Y_s\gg_F B).
\end{equation}
This argument is independent of the relative sizes of the \(T_v\).

\subsection{A uniform ordinary fourth moment and the global bound}\label{sec:q8.3}

To recover \(|f(z)|^4\) we average the difference over a set of
positive mass on which the height is small. First we remove the
height from the epsilon loss. Write \(H_1\) for the full-level
height, with all widths one. Then
\(H_1/N\le H\le H_1\). A full-level chart can be chosen with
bounded real parts, balanced imaginary parts of product
\(H_1\gg_F1\), by the proof of \eqref{eq:q5} at level one. Let
\(\mathcal B\) denote the spectral window of \eqref{eq:q3}. On the inverse
image of a fixed full-level compact set one has
\begin{equation}\label{eq:q35}
 \sum_{f\in\mathcal B}|f(z)|^2\ll_F V B^2
\end{equation}
with the compact set understood in the constant. On
\(H_1\le R\), \(R\ge2\), the bound holds with a further
factor \(O_F(R^{O_F(1)})\). To see this, average over a product
of hyperbolic discs of radii \(c/T_v\) at the point, with small
absolute \(c\). The spherical mean multiplier is bounded below
by a positive field constant. This follows, for instance, by
integrating the real part of the spherical function's Poisson
integral, whose phase has magnitude \(\le |\Re t_{f,v}|c/T_v\).
The averaging density has area mass 1 and supremum \(O_F(B^2)\).
On periodization its multiplicity is bounded by the number of
full-level elements moving the center by a bounded distance.
In reduced coordinates conjugating such an element to the origin
shows all its entries at all places are \(O_F((1+R)^{O_F(1)})\).
Integral lattice counting gives the required polynomial, uniformly
for the subgroup. Bessel's inequality for probability measure now
gives \eqref{eq:q35}, with the single factor \(V\).

Taking \(R=c_F(NB)^{10}\) with a sufficiently large fixed constant,
\eqref{eq:q34} shows every form has at least half its squared mass on
\(H_1\le R\). Integration of \eqref{eq:q35} gives \(\#\mathcal B\ll_F
(NB)^{O_F(1)}\). Thus for \(H>c_F(NB)^{10}\) we have
\(\sum_{f\in\mathcal B}|f(z)|^4\ll_F1\), by \eqref{eq:q34} with \(J\)
large enough. This uses only separate individual decay and a
polynomial count.

Choose a fixed full-level compact set of mass at least \(3/4\).
Its inverse image has the same probability. By the translation
orbit list in Section~\ref{sec:q2} the probability of \(H>h\) is at most
\[
      \ll_F\frac{\sum_{\mathfrak l\mid\mathfrak n}
                \varphi((\mathfrak l,\mathfrak n/\mathfrak l))}
                    {Vh}
      \ll_F \frac{\tau(\mathfrak n)}{\sqrt N\, h}.
\]
Indeed for each orbit integrate over a translation cell and balanced
ratios with \(\mathcal P(y)>h\mathrm N\mathfrak k_s\). Its area is
\(O_F(1/h)\). Here \(\tau(\mathfrak n)\) counts ideal divisors.
Intersect the inverse image with \(H\le c'_F\tau(\mathfrak n)/\sqrt N\).
The resulting set \(\Omega\) has probability at least \(1/2\) for
large enough \(c'_F\).

For each form let \(a_f\) be the average of \(|f|^2\) on \(\Omega\).
Then \(a_f\le2\) and \eqref{eq:q35} gives \(\sum a_f^2\ll_F VB^2\).
By Jensen's inequality,
\[
 \sum_{f\in\mathcal B}|f(z)|^4
 \le 2\sum_{f\in\mathcal B}a_f^2+
 \frac{2}{\mu(\Omega)}\int_\Omega
 \sum_{f\in\mathcal B}(|f(z)|^2-|f(w)|^2)^2\,d\mu(w).
\]
Apply Section~\ref{sec:q7} and use
\(\tau(\mathfrak n)\ll_{F,\varepsilon}N^\varepsilon\) to obtain
\begin{equation}\label{eq:q36}
 \boxed{\displaystyle
  \sum_{f\in\mathcal B}|f(z)|^4
   \ll_{F,\varepsilon}(NB)^\varepsilon NB^2(1+N H(z)^2).}
\end{equation}
For polynomial heights this is the averaging argument just given,
and beyond the cutoff we already proved a stronger bound.
The elementary square inequality now gives the difference estimates
in \eqref{eq:q2} and \eqref{eq:q3} with \(H\) over the entire space. In particular for a fixed level and a fixed point the
ordinary newform fourth moment has the spectral exponent 2 in
the rational parameter, with the constant allowed to depend on
that level and point.

Finally, for \(H\le N^{-1/2}\) take one term of \eqref{eq:q36}. For
\(H\ge N^{-1/2}\) take a maximizing cusp in \eqref{eq:q28} and use
\(D_s\le\sqrt N\). Both arguments give
\[
                 |f(z)|\preceq N^{1/4} B^{1/2}.
\]
This proves \eqref{eq:q1} and \eqref{eq:q4}, since \(B\asymp_F B_f\) for the chosen window.

\subsection{Effective height at intermediate cusps}\label{sec:q8.4}

The individual bounds are now proved. For the moments, identifying
the short nilpotents will allow us to replace \(H\) in \eqref{eq:q36}
and the difference estimates by the smaller height in
\eqref{eq:q2} and \eqref{eq:q3}. Recall
\[
    H_{\mathrm{eff}}(z)=\sup_{(r,s)=O}\frac{Y_s}{\sqrt{D_s}},\qquad
    K_*=\max(1,\sqrt N H_{\mathrm{eff}}(z)).
\]
The height \(Y_s\) includes the numerator \(r\) of the specified
column. Thus the sufficient test for the sharp scale at a point is
\begin{equation}\label{eq:q37}
 Y_s\ll_F\sqrt{D_s/N}\quad\text{for every primitive column}.
\end{equation}
For a denominator of valuation \(a\) at level \(p^{2a}\), the
threshold in its own chart changes from \(p^{-a}\) to
\(p^{-a/2}\). The test still includes the other columns.

Keep \(\mathfrak l\) as the divisor from the integration cusp, independent
of the evaluation column. For the latter put \(g=D_s\) and define
\[
 P_s=\frac{g}{\mathrm N(\mathfrak d_s,\mathfrak l)},\qquad
 Q_s=\frac{\ell}{\mathrm N(\mathfrak l,\mathfrak n/\mathfrak d_s)}.
\]
At one prime put \(n=v(\mathfrak n),\ j=\min(v(s),n),\ i=v(\mathfrak l)\)
and \(b=\min(j,n-j)\). The local exponents of \(P_s,Q_s\) are
\((b-i)_+,(i-n+b)_+\), respectively. Thus
\begin{equation}\label{eq:q38}
 P_s\sqrt\ell\ge\sqrt g,\qquad C Q_s\ge\sqrt g,
                  \qquad P_s\ell\ge g.
\end{equation}

For a scaled nilpotent \(x=t\sigma E_{12}\sigma^{-1}/\sqrt l\)
of \eqref{eq:q12}, before conjugation, put
\(R_0=|\mathrm N_{F/\mathbb Q}t|/\mathrm N\mathfrak k_s\).
Its diagonal congruence gives \(R_0\ge Q_s\). Indeed if \(0<j<n\),
\(v(r)=0\), and \(v(t)+j\ge i\) together with
\(v(t)\ge(n-2j)_+\) proves the claim. At either endpoint
the required exponent of \(Q_s\) is zero. Consequently
\begin{equation}\label{eq:q39}
 |x|\gg \frac{C R_0}{K_*\sqrt g}\gg\frac1{K_*},\qquad
        |x|^2\gg\frac C{\sqrt\ell K_*^2}.
\end{equation}
Here sizes on the left are after conjugation, and the last inequality
uses \(g\le\sqrt N=C\sqrt\ell\). For a nilpotent commutator,
the unscaled multiplier \(t'\) is in \(\mathfrak k_s\) and the
diagonal is divisible by \(\mathfrak n/\mathfrak l\). Thus
\(v(t')-(n-2j)_+\ge(b-i)_+\) by the same calculation with
\(n-i\) in place of \(i\). Its size is
\(\gg P_s/Y_s\gg C/K_*\) by \eqref{eq:q38}. Nonzero determinant estimates
stay unchanged. This proves all minimum estimates needed for \eqref{eq:q14}
on the full module and for Section~\ref{sec:q5} with \(K_*\) replacing \(K\).

For the smaller modules we need the extra factor
\begin{equation}\label{eq:q40}
 \mathrm N(2[x,\Lambda])\le 2^d C^2 R_0/P_s
                    \qquad(x\text{ nilpotent}).
\end{equation}
When \(i\ge b\) use the local proof of \eqref{eq:q13}. When \(i<b\), the
off-diagonal pairing generators in \eqref{eq:q13} by themselves need
not suffice. Use instead the diagonal generator \(2t r s\).
Its valuation is \(v(2)+v(t)+j\), whereas the exponent of
\(C^2 R_0/P_s\) at this prime is
\[
 n-i+v(t)-(n-2j)_+-(b-i)=v(t)+j .
\]
The norm of the ideal \((2)\) accounts for the displayed constant.
There is no factor depending on \(v(\mathfrak n)\) at those primes.
Combining with \eqref{eq:q39} and \(P_s\ell\ge g\) shows that
\(\Lambda_{\mathfrak e}\) has minimum
\(\gg \sqrt{E/\ell}/K_*\).

Two changes to the equal-trace argument suffice. In the direction
count in Section~\ref{sec:q6} replace \(K^2\) inside the parentheses by \(\ell K_*^2\)
using that minimum and the same full-volume index as before.
The resulting first plane term is
\[
       \ll \ell K_*^2\sigma_0 A^3/\Delta
               \ll \sqrt\ell K_*^2\sigma_0 A M^2 .
\]
The second plane term is unchanged. In the matching use
\(XY_0\gg C/(\sqrt\ell K_*^2)\) by \eqref{eq:q39} on a single line
and the exterior estimate on distinct lines. Thus \eqref{eq:q24} holds
with \(\sqrt\ell K_*^2\) in place of \(K^2\).
The constant term in the trace count was already covered by
\eqref{eq:q18}. The multiplier of \eqref{eq:q24} is therefore only
\(L t_0=A t_0/\sqrt\ell\), so the extra \(\sqrt\ell\) cancels.
This proves \eqref{eq:q25} with \(K_*^2\) and the rest of Section~\ref{sec:q7} is identical.
The averaging set of Section~\ref{sec:q8.3} still works since \(H_{\mathrm{eff}}\le H\),
and rapid decay at large \(H\) is unchanged. This proves the
refinement and completes the proofs of Theorems~Q and~R.

\section{Level comparisons and the fixed-point moment}\label{sec:q9}

The comparison with earlier individual bounds depends on the
square-free remainder of the level. Over \(\mathbb Q\) write
\(N=N_0^2N_2\) with \(N_2\) square-free and put \(T=T_f\).
In Saha's notation \(N_1=N_0N_2\). For trivial character the ratio
of \cite[Theorem~3.2]{S} to \eqref{eq:q1}, up to epsilon losses, is
\begin{equation}\label{eq:q41}
 \frac{N_0^{1/6}N_1^{1/3}T_f^{5/12}}{N^{1/4}T_f^{1/2}}
                 =(N_2/T_f)^{1/12}.
\end{equation}
The combined estimate is therefore
\[
       \|f\|_\infty\preceq N^{1/4}T_f^{5/12}
                                  \min(N_2,T_f)^{1/12}.
\]
For \(N=p^{2a}q\) with \(q\) square-free and \(p\nmid q\), the
crossing is at \(q=T\), independently of \(a\). We gain a power of
\(T\) when \(N_2\ge T^{1+\delta}\) for fixed \(\delta>0\).
At perfect squares Saha has the stronger spectral exponent.

For forms in Theorem~R covered by Assing
\cite[Theorem~1.1, p.~1561]{A}, write
\(\mathfrak n=\mathfrak n_0^2\mathfrak n_2\), with
\(\mathfrak n_2\) square-free, and put \(N_2=\mathrm N\mathfrak n_2\).
The ideals \(\mathfrak n_0,\mathfrak n_2\) may share prime factors.
At the real places Assing's product
\(\prod_v\max(1/2,|t_{f,v}|)\) is comparable to \(B_f\).
Since \((\mathrm N\mathfrak n_0^2)^{1/4}N_2^{1/3}
=N^{1/4}N_2^{1/12}\), his two terms for trivial central character
in probability normalization are, up to constants and epsilon losses,
\(N^{1/4}B_f^{5/12}N_2^{1/12}\) and \(N^{1/4}B_f^{1/4}\).
The second divided by the first is
\(B_f^{-1/6}N_2^{-1/12}\le1\). The ratio of the leading term to
the scale in \eqref{eq:q4} is \((N_2/B_f)^{1/12}\).
Thus for \(N_2\ll B_f\) the earlier estimate already implies
\eqref{eq:q4}, with a power advantage if \(N_2\le B_f^{1-\delta}\).
Here \eqref{eq:q3} gives the additional information on fourth
moments at individual cusps. For \(N_2\ge B_f^{1+\delta}\),
\eqref{eq:q4} saves at least \(B_f^{\delta/12}\) on the leading
term before epsilon losses.

At square-free level the difference estimate in \eqref{eq:q2}
recovers the exponents of \cite[Theorem~3]{St} unconditionally.
We count the split shells occurring in \eqref{eq:q11}. Steiner's
full counting conjecture \cite[Conjecture~1]{St} remains outside
this argument. Templier \cite[Theorem~1.2]{T} and Steiner
\cite[Theorem~1]{St} give the
respective unconditional sup-norm bounds
\begin{equation}\label{eq:comp}
  T^{5/12}N^{1/3},\qquad T^{3/4}N^{1/4}.
\end{equation}
The eigenvalue exponents are \(5/24\) and \(3/8\). The bounds cross
at \(N=T^4\). For \(N>T\) the saving over their minimum is
\(\min((N/T)^{1/12},T^{1/4})\). At \(N=T^2\) the exponent drops
from \(13/12\) to \(1\). Section~\ref{sec:10} compares the remaining
square-free ranges. Appendix~\ref{sec:barriers} discusses a stronger
hypothetical bound.

\subsection*{The fixed-point fourth moment}

Chamizo \cite[pp.~238--239]{Ch} considers the two groups below.
Assing and Humphries \cite[Conjecture~1.1 and Theorem~1.2]{AH}
formulate the question at general fixed level \(q\) and prove
the estimate at Heegner points of fixed negative fundamental
discriminant and level \(q\). At each fixed level Theorem~Q bounds the
newspace contribution at every fixed point. We give the oldspace
argument for level two.

In fact the earlier square-free difference estimate suffices here.
At levels one and two its height cutoff allows any fixed multiple
of \(N^{-1/2}\). Choose that multiple to cover the required points
\(z,2z\) and a fixed compact set \(\Omega\) of positive mass.
For \(|t_f|\le\max(3,2T)\) the average \(a_f\) of \(|f|^2\)
over \(\Omega\) is at most \(\mu(\Omega)^{-1}\). Integrating
\eqref{eq:q35} over \(\Omega\) thus gives
\(\sum_f a_f^2\le\mu(\Omega)^{-1}\sum_f a_f\ll_\Omega T^2\). The averaging argument of
Section~\ref{sec:q8.3} therefore gives the ordinary newspace
moment with a constant independent of \(T\).

\begin{corollary}[Chamizo's Conjecture~1.1 {\cite{Ch}}]
Let \(\Gamma=\mathrm{PSL}_2(\mathbb Z)\) or
\(\Gamma_0(2)/\{\pm I\}\), and take an orthonormal basis of
cuspidal eigenfunctions \(u_j\) diagonalizing the Hecke operators
away from the level. For every fixed \(z\in\mathbb H\) and \(T\ge1\),
\[
 \sum_{T<|t_j|\le 2T}|u_j(z)|^4\ll_{z,\varepsilon} T^{2+\varepsilon}.
\]
\end{corollary}

\begin{proof}
Only the oldspace at level two requires a further argument.
For the newspace at each level apply \eqref{eq:q2} with window
\(\max(3,2T)\). The height factor and the change of measure are
bounded for fixed \(z\). At level two each level-one form \(f\)
of probability norm one gives two unit lifts \(f(z),f(2z)\).
The trace of the second down the degree-three cover is
\[
 f(2z)+f(z/2)+f((z+1)/2)=\sqrt2\,a_f(2)f(z).
\]
Here \(a_f(2)\) is the normalized Hecke eigenvalue. The Gram entry
\(\sqrt2\,a_f(2)/3\) has modulus at most
\(\sqrt2(2^{7/64}+2^{-7/64})/3<1\) by \cite[Theorem~1]{BB}.
For any orthonormal basis \(u_1,u_2\) of this block,
\(\sum_i|u_i(z)|^2\) is the squared norm of point evaluation.
The inverse Gram matrix bounds it by
\(O(|f(z)|^2+|f(2z)|^2)\). Squaring gives
\(\sum_i|u_i(z)|^4\ll |f(z)|^4+|f(2z)|^4\).
Strong multiplicity one away from \(2\) separates the blocks.
The level-one estimate at both points now gives the result.
\end{proof}

\clearpage
\part{Spectral savings for all signatures}\label{part:two}

\section{Number fields, the level and the amplifier}\label{sec:7}

We retain the independent square-free argument for Theorem~F.
We continue to use probability measure and trivial central character,
now allowing all signatures and ideal classes. A longer amplifier
reduces the diagonal term. The difficulty is to obtain cancellation
off the diagonal while retaining the level factor for each pair
of maps. All amplifier parameters are local to Part~II.

For a fixed number field \(F\), let \(d=[F:\mathbb Q]\) and put
\(e_v=1,2\) according as \(v\) is real or complex. Let \(\mathfrak n\)
be the square-free level ideal and \(\lambda_v\) the Laplace eigenvalue
at \(v\) for the metric of curvature \(-1\). Define
\[
  T_v=(1+\lambda_v)^{1/2},\quad B=\prod_{v\mid\infty}T_v^{e_v},
  \quad P=B^2,\quad N=\mathrm N\mathfrak n .
\]
We consider the adelic newforms of \cite[Theorems~1--2]{BHMM}, including all their
components. Write \(B=B_{\mathbb R}B_{\mathbb C}\) according to place
type. For \(F_0\) the largest totally real subfield put
\[
  \begin{gathered}
   m=[F:F_0],\quad a=\max(2,2m-2),\quad b=2a+2,\quad K=40md, \\
   \omega=(100K2^K)^{-1},\quad \rho=\omega/(10^6K^2),\quad \eta=\rho/(100db^2).
  \end{gathered}
\]
Set \(\kappa=1/(50d)\) and define the level range and the level
factor in the first amplifier by
\[
  \nu_F=\begin{cases}1/40 & m=1,\\
  \kappa/(2b) & m\ge2,
  \end{cases}
  \qquad
  R_F=\begin{cases}
  N^{1/3} & m=1,\\
  \min(N^{1/3},B^{2\kappa/(3b^2)}) & m\ge2 .
  \end{cases}
\]

We use two amplifier lengths to compare with the two estimates
of \cite{BHMM}. The complementary estimate \eqref{eq:field19}
below controls both terms of their first bound.

\begin{theoremF}
Uniformly in the individual \(T_v\), for \(N\le B^{\nu_F}\),
\begin{equation}\label{eq:field4}
  \|\phi\|_\infty\preceq
  (N/R_F)^{1/2} B^{1/2-1/(2b)-\eta/2}.
\end{equation}
For totally real fields, including \(\mathbb Q\), this gives
\(N^{1/3}B^{5/12-\eta/2}\). For general fields, \eqref{eq:field4} and \eqref{eq:field19}
together save \(B^{\eta/2}\) over the smaller applicable bound of
Blomer--Harcos--Maga--Mili\'cevi\'c in this range.
For any fixed field one also has
\begin{equation}\label{eq:field4a}
  \begin{gathered}
   N\le B^{1/40},\qquad B_{\mathbb C}\le B^{2/3-2\eta}N^{-2/3} \\
   \Longrightarrow\quad \|\phi\|_\infty\preceq N^{1/3}B^{5/12-\eta/2}.
  \end{gathered}
\end{equation}
\end{theoremF}

The second condition in \eqref{eq:field4a} is automatic in the totally real case.
For mixed signatures \eqref{eq:field4a} extends the level range when the complex
factor is small. For example, \(B_{\mathbb C}\le B^{3/5}\) suffices
throughout the level interval in \eqref{eq:field4a}. Section~\ref{sec:10} compares
the estimates with both bounds of \cite{BHMM}.

For \(F=\mathbb Q\) one may use \(B=\sqrt{1+\lambda}\) in \eqref{eq:field4}.
For odd classical forms, the archimedean reflection acts by a sign.
The pre-trace argument below uses rotations only, and the Fourier
estimate in that case is \cite[Proposition~3.1]{T} applied at the
Atkin--Lehner height. In a reduced full-level chart this height is
at least \(Y/N\) since every cusp width divides \(N\).
The proofs of \eqref{eq:q1} and \eqref{eq:field4} are independent.

We prove \eqref{eq:field4} and the following complementary estimate in the \emph{same}
range \(N\le B^{\nu_F}\).
\begin{equation}\label{eq:field19}
  \boxed{\quad
  \|\phi\|_\infty\preceq B^{-\eta/2}
  (N^{1/3} B^{5/12}+N^{1/4} B_{\mathbb R}^{1/4} B_{\mathbb C}^{1/2}) .\quad}
\end{equation}
The two estimates together improve the BHMM envelope throughout this
range, even for \(m>2\). Section~\ref{sec:8} treats short distances.
Curvature at a complex place controls the term in \eqref{eq:field19}
that can dominate for mixed signatures. Section~\ref{sec:9} adapts
the signed second moment of \cite{PW1,PW2,PW3} to the marked lines
at the level primes. We give the argument with its full dependence
on the level.

Write \(\mathcal O=\mathcal O_F\), \(\mathcal N\) for absolute
ideal or field norm, and \(|u|_\infty=\prod |u_v|^{e_v}\) with ordinary
local absolute values. The amplifier length depends on which
estimate we are proving.
\[
  \begin{array}{c|c|c}
  \text{estimate} & \beta & L\\ \hline
  \eqref{eq:field4} & b & B^{1/b+\eta}R_F\\
  \eqref{eq:field19},\ \eqref{eq:field4a}&6&B^{1/6+\eta}N^{1/3}
  \end{array}
  \qquad l=1/\beta+\eta,\qquad X=L^{1/d}.
\]
The two rows can give distinct lengths even if \(b=6\).
We may assume \(B\) large, since bounded \(B\) leaves finitely many
levels with bounded spectrum. Throughout Sections~\ref{sec:7}--\ref{sec:9}
\[
  N\le L^\gamma,\quad \gamma=1/7,\qquad
  1/\beta\le \log L/\log B<1/5 .
\]
Indeed \(N\le B^{1/40}\) implies \(N^{7-1/3}\le B^{1/6}\)
in the second row and for totally real fields. In the range of \eqref{eq:field4}
and \eqref{eq:field19} for \(m\ge2\) one has the stronger \(N\le L^{\kappa/2}\)
since \(N\le B^{\kappa/(2b)}\) and \(L\ge B^{1/b}\).
Letters for matrix entries, traces and counts in this part are
local to the argument.

Here is the role of the level in the proof. The diagonal in the
pre-trace inequality costs \(NB/L\) in the squared norm. In the
totally real case the largest off-diagonal count by volume alone
would cost \(\sqrt B L^2\). Balancing the two gives
\(L=B^{1/6}N^{1/3}\). Lengthening the amplifier by \(B^\eta\)
requires a power saving on the latter term while keeping its full
level dependence. We obtain the saving near the diagonal by a small
volume in one place and away from it by cancellation. The second
moment that detects this cancellation must retain two factors of
\(1/N\), one for each of the two pairs of maps. This explains
the separate treatment of the exceptional residues in Section~\ref{sec:9.3}.

\subsection{Reduction without growing chart constants}\label{sec:7.1}

For any fractional ideal \(J\), every translate of its embedding
lattice in a product of intervals and disks of radii \(H_v\) has
\begin{equation}\label{eq:field20}
  O_F(1+\prod H_v^{e_v}/\mathcal N J)
\end{equation}
points. Subdivide one interval or disk until the product of the
diameters, each raised to \(e_v\), is strictly less than
\(\mathcal N J\). Two points in a subbox then coincide by the norm
bound on their difference. For nonzero points of \(J\) in a box
centered at the origin the same norm bound absorbs the \(1\).
For a translate one must retain it unless the volume is
\(\gg_F\mathcal N J\). In polynomial-sized
boxes in fixed fractional ideals a nonzero element has \(\preceq1\)
factorizations into two elements of specified fixed fractional ideals.
Use the ideal divisor bound after clearing denominators, and then the
logarithmic unit lattice. Nonzero norms and the bounds at the other
places give polynomial lower bounds at every place as well.

To keep the charts independent of the level, we record the level
structure by a marked line at each prime dividing \(\mathfrak n\).
We work in a fixed finite collection of rank-two modules
\[
  E_I=I\oplus\mathfrak t I^{-1},
\]
where \(\mathfrak t\) runs over fixed ordinary ideal class representatives
and \(I\) over a second such list. In a given chart sum the determinant
ideal \(\mathfrak t\) is fixed. By the Steinitz classification a rational
basis change puts the finite lattice of an adelic point in this list.
Indeed intersect its finite translates of \(\widehat{\mathcal O}^2\)
with \(F^2\) and use their locally recovered lattice. The remaining
finite data are one line in each \(E_I/\mathfrak p E_I\) for
\(\mathfrak p\mid\mathfrak n\), since the level group stabilizes the
first coordinate line. They are allowed to vary.

At each infinite place use upper half-space \(z=(x,y)\), with
\(x\in F_v,\ y>0\), and the ordinary metric of curvature \(-1\).
For \(D=\left(\begin{smallmatrix}a_1&b_1\\c&d'\end{smallmatrix}\right)\)
of determinant \(h\) positive at real places, the action is
\begin{equation}\label{eq:field21}
  \begin{aligned}
   D z&=\left(\frac{(a_1 x+b_1)\overline{(cx+d')}+a_1\bar c y^2}{U},
  \frac{|h|y}{U}\right),\\
   U&=|cx+d'|^2+|c|^2y^2,\\
   \cosh d(z,z')&=1+\frac{|x-x'|^2+(y-y')^2}{2yy'} .
  \end{aligned}
\end{equation}
A real orientation reversal acts by reflection as usual. For the
adelic spherical convention arbitrary finite representatives can
be used, keeping any orientation choice fixed in a chart. All changes
between the charts for a fixed determinant ideal below have determinant
one.

Put \(Y=\prod y_v^{e_v}\). By determinant-one isomorphisms of the
modules, transporting their lines as well, we can arrange
\begin{equation}\label{eq:field22}
  Y\gg1,\qquad y_v\asymp Y^{1/d},\qquad |x_v|\ll1.
\end{equation}
Indeed the embedding of rows \((c,d')\in E_I^\vee\) (the module dual)
by \((cx+d',cy)\) has real covolume a fixed multiple of \(Y\).
Minkowski gives a nonzero row with \(\prod U_v^{e_v}\ll Y\).
Its image on \(E_I\) is an integral ideal. Scale the row to have
image \(\mathfrak t J^{-1}\) for an appropriate \(J\), with multiplier
of bounded absolute norm. The surjection splits and the kernel is
isomorphic to \(J\) by determinants. Complete it to a determinant-one
isomorphism \(E_I\to E_J\) by adjusting a unit. Formula \eqref{eq:field21} gives
the lower bound in \eqref{eq:field22}. Diagonal unit matrices of determinant one
balance the heights and translations in \(J^2\mathfrak t^{-1}\)
bound the horizontal coordinates.

We need smooth weights \(\psi_J\) on slightly enlarged sets \eqref{eq:field22}
such that
\begin{equation}\label{eq:field23}
  \sum_J\sum_{D:E_J\simeq E_I,\ \det D=1}\psi_J(D^{-1}w)=1.
\end{equation}
Choose cutoffs equal to one on the covering regions with bounded
derivatives, using the logarithms for the height conditions, and divide
by their orbit sum. Only finitely many changes relate the enlarged
sets. If \(c\ne0\), \eqref{eq:field21} gives \(Y Y'\le(\mathcal N c)^{-2}\ll1\),
so both points are in fixed compact sets and proper discontinuity
applies. If \(c=0\), the diagonal entries generate fixed ideals,
balance bounds their absolute values, and the horizontal coordinates
bound the translation. Thus derivatives of fixed order are uniformly
bounded on the support. Both signs are included in \eqref{eq:field23}.

At a reduced point we have the Fourier estimate
\begin{equation}\label{eq:field24}
  |\phi(z)|^2\preceq B^{1/3}+ BN/Y .
\end{equation}
Here and below evaluation keeps the finite data of the chart.
To see the level factor, write the finite component as a fixed
diagonal lattice representative times \(k_f\in
\mathrm{GL}_2(\widehat{\mathcal O})\). By \cite[Lemma~2, (4.8)]{BHMM} the
product of finite height factors is bounded below by a field
constant times \(1/N\). At an unramified place it is the absolute
determinant divided by the squared norm of the bottom row in the
local maximum norm. At a level prime there can be one additional
factor \((\mathcal N\mathfrak p)^{-1}\). The row norms of the
diagonal representative times \(k_f\) are fixed. Right Atkin--Lehner
operators preserve the absolute value by newness. Lemma~4 of \cite{BHMM}
therefore puts the point into the Fourier chart of their Lemma 9
with infinite height \(\gg Y/N\). Their estimate is
\(\preceq B^{1/6}+(BN/Y)^{1/2}\). Here their complex spectral
parameter is half the curvature-normalized parameter
\(\tau_v\) in \(\lambda_v=e_v^2/4+\tau_v^2\). Comparability of the
shifted products follows also at bounded places from \cite[Theorem~1]{BB}.
In particular \(Y>L\) gives \(\preceq NB/L\) in \eqref{eq:field24}.
We henceforth impose \(Y\le L\).

\subsection{Correspondences with the marked lines}\label{sec:7.2}

Fix an auxiliary ideal \(\mathfrak q\) of norm \(>100^d\), independent
of the level. Let \(\Gamma\) be the determinant-one automorphisms of
\(E_I\) congruent to the identity modulo \(\mathfrak q\) and preserving
all marked lines. For \(h\equiv1\bmod\mathfrak q\) totally positive,
prime to the level, let \(\mathcal M(h)\) consist of endomorphisms
of determinant \(h\) subject to those same conditions. Set
\[
  H_h f(z)=(\mathcal N h)^{-1/2}
  \sum_{A\in\mathcal M(h)/\Gamma} f(A^{-1}z).
\]
Right cosets correspond exactly to submodules of index ideal \((h)\).
The determinant-\(h\) map to such a submodule exists by Steinitz
and a unit adjustment. Modulo the auxiliary ideal prescribe the
identity, and at all other level primes an invertible matrix of
determinant \(h\) preserving the line. These reductions are attained
by right composition with determinant-one automorphisms. Indeed
upper and lower elementary matrices over the finite local rings
generate their special linear groups and lift by the Chinese
remainder theorem in the two off-diagonal ideals. At shared primes
the identity already preserves the line. Two such choices differ
by \(\Gamma\).

For the restriction \(f\) of the adelic vector to this chart,
\(H_p\) at the chosen unramified primes is exactly the normalized
Hecke correspondence. In a finite basis of the lattice the above
representatives lie in the stabilizers away from the prime and run
through the index-prime cosets there. Left translation by \(A^{-1}\)
returns the finite data and gives the indicated action at infinity.
The squared norm of \(f\) for ordinary product hyperbolic measure
on the chart cover is \(\preceq N\). Indeed the full finite level
index is \(\prod_{\mathfrak p\mid\mathfrak n}(1+\mathcal N\mathfrak p)\).
In the adelic integral of the square, a component with fixed finite
data is weighted by the reciprocal index times a field constant,
by disintegration over the finite right coset. In passing from the
projective stabilizer to the exact lattice stabilizer we must also
allow homotheties. If \(A E_I=\mathfrak a E_I\), taking determinant
ideals gives \(\mathfrak a^2=(\det A)\). The map \(A\mapsto
[\mathfrak a]\) therefore has image in \(\mathrm{Cl}(F)[2]\),
and its kernel stabilizes the lattice exactly after global scaling.
This index is at most \(|\mathrm{Cl}(F)[2]|\), also after restricting
to the marked lines. For the exact stabilizer the determinant
modulo scalar units costs at most the unit square-class index.
Both indices depend only on \(F\), as does the degree of the
additional auxiliary cover. This is the component description of \cite[\S~2]{BHMM} with the
additional fixed cover. In particular no summation over the different
markings is needed for a pointwise estimate.

Choose one prime of \(F\) over each rational prime of \([L,2L]\)
splitting completely in a fixed normal extension containing the normal
closure and the narrow ray class field of modulus \(\mathfrak q\).
Exclude primes dividing the level or the fixed chart data. The prime
number theorem of Chebotarev for the fixed extension loses at most
\(O_F(1+\log N)\) primes by these exclusions. By class field theory
and balancing by ray units we get generators \(p\equiv1\bmod\mathfrak q\)
positive at real places with \(|p_v|\asymp X\), in number
\(\asymp L/\log L\). Write \(n=pq\), using such generators, including
\(p=q\), combining repetitions. Thus \(|n_v|\asymp X^2\).

Adjugation gives self-adjointness. For products of the chosen primes,
counting lattice chains gives
\[
 H_h H_k=\sum_{u\mid(h,k)}H_{hk/u^2},
\]
where we use the corresponding generators as divisors. At a prime the
intermediate line is unique unless the final image vanishes modulo
that prime, when there are \(1+\mathcal N p\) choices. The excess
gives the lower power after normalization. Iteration and coprime
factorization prove the formula. In particular for eigenvalue \(u\)
at \(p\) the next eigenvalue is \(u^2-1\).

We need a multiplier bounded below at the chosen spectral tuple
and a kernel supported at short distances. We use the product
radial kernel \(k\) with local multiplier
\((\widehat b_1(t-T_v)+\widehat b_1(t+T_v))^2\), where \(b_1\)
is the self-convolution of an even nonnegative smooth bump of positive
integral supported in \([-1/16,1/16]\), with Fourier phase \(-its\).
The multiplier is bounded below at \(\tau_v\), by positivity of
the Fourier transform on the real axis and \(\big||\tau_v|-T_v\big|\le2\)
for real parameters. For imaginary parameters integrate against
\(\cos(T_v s)\cosh(|\tau_v|s)\). Both kernel and convolution square
root are supported at distance \(\le1\). At distance \(r>0\),
\begin{equation}\label{eq:field25}
  \begin{aligned}
   |k_v(r)|&\ll\min(T_v^{e_v},T_v^{e_v/2}r^{-e_v/2}),\\
   k_v(r)&=T_v^{e_v/2}\sum_\pm e^{\pm iT_v r}a_{v,\pm}(r),\\
   |a_{v,\pm}^{(j)}|&\ll r^{-e_v/2-j}\quad(j=0,1).
  \end{aligned}
\end{equation}
For detail, the inverse transform \(g\) is the self-convolution of
\(2b_1(s)\cos(T_v s)\), a sum of the two oscillations times compact
profiles of bounded derivatives, by extracting one oscillation before
convolution. In spherical inversion \cite[\S~9.2]{BHMM} the kernels are
constant multiples of \(-g'(r)/\sinh r\) in dimension three and
\(-\int_r^\infty g'(s)(\cosh s-\cosh r)^{-1/2}ds\) in dimension two.
Use \(|g'(r)|\ll\min(T_v,T_v^2 r)\). In dimension two put \(s=r+u\)
and extract the phases at \(r\). The denominator is \(\sqrt{u(2r+u)}\)
times a smooth positive factor. Before normalization the remaining
profiles after \(j\) derivatives are \(O(T_v r^{-1/2-j}u^{-1/2})\),
with a further \(u\)-derivative costing \(O(1/u)\). Integrate absolutely
to \(1/T_v\) and by parts beyond. For \(r<1/T_v\) the uniform bound
follows from \(T_v^2 s\) up to \(2/T_v\) and integration by parts
thereafter with denominator comparable to \(s\).

Write \(S_h(k)=\sum_{D\in\mathcal M(h)} k(d(z,Dz))\) with vector
distances. With bounded weights \(w_n\) we have
\begin{equation}\label{eq:field26}
  \frac{|f(z)|^2}{N}\preceq
  \frac{S_1(|k|)}{L}+
  \frac{1}{L^3}\sum_n S_n(|k|)+
  \frac{1}{L^4}\left|\sum_n w_n S_{n^2}(k)\right|.
\end{equation}
Indeed use the sum of squares of the two operators
\(\sum_p x_{p,j}H_{p^j}\), \(j=1,2\), with signs of the corresponding
eigenvalues. Its eigenvalue is \(\gg (L/\log L)^2\) by
\(|u|+|u^2-1|\ge1/2\). The expanded coefficients are \(O(L)\)
at 1 and \(O(1)\) at \(n,n^2\). Apply each sum to the periodized row
of the convolution square root and project onto \(f/\|f\|_2\), with
zero restriction trivial. The rows are square integrable by compact
support and proper discontinuity. Commutation and unfolding give
diagonal \(S_h(k)/\sqrt{\mathcal N h}\). The norm bound above and
absorption of \(L^2/\mathcal N n\) into the weights give \eqref{eq:field26}.

\section{Short distances over a number field}\label{sec:8}

Absolute values suffice for the first two terms of \eqref{eq:field26}
and for the part of the last term in which at least one local
distance is small. We start on the original kernel support
\(r_v\le1\) and impose \(r_v\ll R_v\), with \(R_v\le1\).
Write \(A=\prod_{\mathrm{real}}R_v,\ C=\prod_{\mathrm{complex}}R_v\)
and \(D=A C^2\). We need only \(R_v\gg X^{-db}\). Empty products
equal 1. For an endomorphism with entries \(a_1,b_1,c,d'\),
determinant \(n^j\), write \(w=a_1-d',\ t=a_1+d',\ Z_j=X^j\),
and locally \(\nu^2=n^j\), taking \(\nu=n\) for \(j=2\).
Conjugate to the base point and divide by \(\nu\) to get
\[
  \frac{1}{\nu}\begin{pmatrix}a_1-cx&(b_1+w x-cx^2)/y\\
  cy&d'+cx\end{pmatrix}.
\]
Its singular values are \(\exp(\pm r_v/2)\) by \eqref{eq:field21}.
On the original support their sum bounds the absolute trace by
\(2\cosh(r_v/2)\le2\cosh(1/2)<4\). The matrix is within \(O(R_v)\)
of the special orthogonal or unitary group. Thus \eqref{eq:field22}
gives
\begin{equation}\label{eq:field27}
  \begin{aligned}
  |a_1|,|d'|,|c|y,|b_1|/y&\ll Z_j,\qquad |t/\nu|<4,\\
  |\Im(t/\nu)|,\ |\Re((w-2cx)/\nu)|&\ll R_v,\\
  |b_1+w x-cx^2+\bar c y^2\nu/\bar\nu|&\ll Z_j y R_v .
  \end{aligned}
\end{equation}
Fixed enlargements of the counting boxes affect only the estimates
with implied constants. We use the strict trace bound for separation
before any enlargement. We may discard the marked lines for sparse
boxes, but retain their index for larger boxes and in the signed
sum of Section~\ref{sec:9}.

\subsection{Algebraic separation and initial counts}\label{sec:8.1}

Suppose \(m\ge2\). For \(u\in\mathcal O\) with \(|u_v/n_v|\ll1\),
take the product of
\(\sigma(u)\tau(n)-\tau(u)\sigma(n)\) over unordered pairs of
distinct embeddings agreeing on \(F_0\). Its square is a rational
integer by Galois invariance. Each embedding occurs \(m-1\) times,
and every complex conjugate pair occurs. If the product is nonzero,
\begin{equation}\label{eq:field28}
  1\ll L^{2m-2}\prod_{\mathrm{complex}}|\Im(u_v/n_v)|.
\end{equation}
In the zero case \(u/n\) is integral. Indeed the ideals of two
distinct conjugates of \(n\) in the normal closure are coprime.
At each rational prime selected the decomposition group is trivial,
so the contractions of a given prime upstairs via distinct embeddings
are distinct, and we chose just one prime over it. Equal conjugate
quotients then have denominator dividing coprime ideals. This applies
also to repeated factors of \(n\).

It follows that the number of products \(n\) whose complex arguments
lie in specified arcs of lengths \(O(V_v)\), with \(V_v\le1\), is
\(O(1+L^a\prod V_v)\). Subdivide one arc into a sufficiently large
constant times this many pieces and compare any two products in a
cell by \eqref{eq:field28}. Integrality of the quotient forces equality of their
ideals by the number of prime factors, then of their fixed generators.

Now take a contributing matrix of determinant \(n^2\) with
\(w^2+4b_1c\ne0\), still on the original support. Applying
\eqref{eq:field28} to \(t\) gives
\begin{equation}\label{eq:field29}
  C\gg L^{-a}.
\end{equation}
Indeed, in the zero-product case \(t/n\) is integral. Both the matrix and
\(n\) reduce to the identity and \(1\), respectively, modulo
\(\mathfrak q\), so \(t/n-2\in\mathfrak q\). By \eqref{eq:field27}
each conjugate of \(t/n-2\) has modulus less than \(6\). Counting complex places twice gives
\(\mathcal N(t/n-2)<6^d<\mathcal N\mathfrak q\), forcing \(t=2n\).
This contradicts \(t^2-4n^2=w^2+4b_1c\ne0\). For \(m=1\),
\eqref{eq:field29} holds trivially.

For determinant 1 the count is \(O(1+YD)\) by \eqref{eq:field27} with scale 1.
For \(c=0\) and determinant \(n^j\) the count over the products
is \(\preceq L^2(1+L^j YD)\) by factoring the two diagonal entries
and applying \eqref{eq:field20} to \(b_1\). For \(j=2,\ c\ne0,\ w^2+4b_1c=0\)
the normalized trace is \(\pm2\). The squared Frobenius distance
to that signed identity is \(2\cosh r_v-2\), so \(|c|y,|w|\ll Z_2R_v\).
The count is \(\ll L^6D^2\), since there are \(O(L^2D/Y)\)
nonzero \(c\), then \(O(L^2D)\) choices of \(w\) if any such \(c\)
exists, \(b_1\) is determined and \(t=\pm2n\).

For \(j=1,c\ne0\) the count \(M_1\) is \(\preceq L^4\) by choosing
\(n,a_1,d'\) and factoring \(a_1d'-n=b_1 c\). If the latter vanishes
use the divisors of \(n\) and count \(c\). When \(D<L^{-1}\) we need
both estimates
\begin{equation}\label{eq:field30}
  M_1\preceq L^2+L^{a+2} A C,\qquad
  M_1\preceq L^2+L^{5/2}\sqrt A .
\end{equation}
For the second, enlarge the complex radii to product
\(C'=\min(1,(L A)^{-1/2})\). This is possible also when there are
no complex places, in which case \(C'=1\). Divide \(\arg n_v\)
into arcs of the enlarged widths at all complex places. In each
of \(O(1/C')\) cells, for fixed \(c\) the possible \(w\)'s lie in
strips of those relative widths and in the real intervals of \eqref{eq:field27}.
Cover the strips by \(O(1/C')\) products of disks at those widths.
This gives \(O((1+LA(C')^2)/C')\) choices by \eqref{eq:field20}.
Likewise the imaginary constraint on \(t/\nu\) gives
\(O((1+L(C')^2)/C')=O(LC')\) choices for \(t\).
The last line of \eqref{eq:field27} permits \(O(1+LY A(C')^2)\) values of
\(b_1\) given \(c,w\) and the cell. The phase varies by at most
the enlarged widths. These entries determine \(n\). Multiplying
with \(O(L/Y)\) choices of \(c\) gives \(\preceq L^2/C'\).

For the first estimate in \eqref{eq:field30}, fix \(c\) and group the complex sizes
\(\max(R_v,|w_v-2c_vx_v|/(c_0 X))\) into dyadic bins \(U_v\) with
\(c_0\) large. Write \(U=\prod U_v\). The number of \(w\)'s is
\(O(1+LAU^2)\). If \(LAU^2\ge1\), the real-part condition restricts
\(\arg n_v\) to arcs of length \(O(R_v/U_v)\), using the whole
circle in the bottom bin. By \eqref{eq:field28} and the arc count, there are
\(O(1+L^a C/U)\) products. For each, \(b_1\) has \(O(1+LYD)\)
choices and \(t\) at most two. Thus the cost is
\(\ll (L/Y)(L+L^{a+1}AC)(1+LYD)\), as required.
If \(LAU^2<1\) there are boundedly many \(w\)'s. Repeat the preceding
strip calculation for \(t,b_1\) with \(C'=\max(C,L^{-1/2})\).
Now \(A(C')^2\le L^{-1}\), so the count is
\(\ll(L/Y)(C')^{-1}(LC')(1+LY A(C')^2)\ll L^2\).
If the complex set is empty then \(U=C=1\) and \(LA<1\), so only this last case occurs.

Write \(G\) for the square count with \(c\ne0,\ w^2+4b_1c\ne0\).
We have
\begin{equation}\label{eq:field31}
  G\preceq L^2+L^4 A+L^6 A^2 C^2.
\end{equation}
Indeed, after choosing \(c\), subdivide the arguments of \(n\)
and cover the strips for \(w\) as above. This gives
\[
  G\preceq (L^2/Y) C^{-2}(1+L^2D)(1+L^2 YD),
\]
because \(w^2+4b_1 c=(t-2n)(t+2n)\ne0\) gives \(\preceq1\)
choices for \(t,n\) once \(c,w,b_1\) are given. For \(L^2D\ge1\)
this gives the last term of \eqref{eq:field31}. Otherwise enlarge \(C\) to
\(\min(1,(L^2 A)^{-1/2})\) to get \eqref{eq:field31}.

\subsection{A curved constraint at complex places}\label{sec:8.2}

Even when \eqref{eq:field29} is weak, a thin complex box nearly
determines \(b_1\) from \(w\) for fixed \(c\). Three admissible
values on a suitably chosen short progression would force a second
divided difference to vanish, contrary to curvature at one complex
place.
With \(\kappa=1/(50d)\) we claim
\begin{equation}\label{eq:field32}
  C\le L^{-2+\kappa}
  \quad\Longrightarrow\quad G\preceq L^{4-\kappa}.
\end{equation}
There is at least one complex place. Put \(Z=X^2,\ W=w-2cx\).
Use complex dyadic bins \(U_v\) for \(\max(R_v,|W_v|/(c_0 Z))\)
as before, and \(U=\prod U_v\). For fixed \(c\), there are
\(O(1+L^2 A U^2)\) choices of \(w\). For each, the constraint on
\(\Re(W/n)\) confines \(n/\bar n\) at complex places to within
\(O(R_v/U_v)\) of \(-W/\bar W\), except in the bottom bin where
a full circle is harmless. Hence for \(b_1\) we have the bound
\(O(1+L^2 Y A C^2/U^2)\). At the real places use \eqref{eq:field27} directly.

If \(U<L^{-1}\), there are \(O(1)\) choices of \(w\) per \(c\).
The last line of \eqref{eq:field27} puts \(b_1\) near translated circles of
radii \(O(Zy_v)\). Enlarge the complex widths to product
\(C'=(L^2Y)^{-1/2}\), possible by the hypothesis and \(Y\le L\).
Cover by \(O(1/C')\) products of disks of the enlarged relative widths,
each with \(O(1)\) choices by \eqref{eq:field20}. Thus the total is
\(\preceq L^3/\sqrt Y\). When \(U\ge L^{-1}\), multiplying the bounds
above with \(O(L^2/Y)\) choices of \(c\) gives
\[
  \preceq L^2/Y+L^4 U^2/Y+ L^4 C^2/U^2+L^6 C^2 .
\]
This suffices unless \(Y<L^{2\kappa}\) and \(U>L^{-2\kappa}\).
In this remaining case there are \(O_F(1)\) choices of \(b_1\) for
fixed \(c,w\), since the product of allowed widths tends to zero.

Choose \(\beta_v\ge0\) at complex places with \(R_v\le L^{-\beta_v}\)
and \(\sum\beta_v=2-\kappa\), and put \(\beta_v=0\) at real places.
Take \(v_0\) with largest \(\beta_v\), so \(\beta_{v_0}\ge3/d\).
Discard \(c\) with \(|c_{v_0}|y_{v_0}/Z\le L^{-2\kappa}\).
They cost \(\preceq L^{4-4\kappa}\) by \eqref{eq:field20} for nonzero \(c\)
and the preceding bounds. At each complex place with
\(\beta_v>4\kappa\), \(|W_v|\gg ZL^{-2\kappa}\), and
\begin{equation}\label{eq:field33}
  b_1=-w x+cx^2+\bar c y^2 W/\bar W
  +O(Zy L^{-\beta_v+2\kappa}).
\end{equation}

To quantify this obstruction, set
\(u_v=2\beta_v/5+1/(10d)\) and \(J=\lfloor L^{2\kappa}\rfloor\).
Choose a nonzero \(h_1\in\mathcal O\) with
\(|(h_1)_v|\asymp Z L^{-u_v}\) at all places. The product of
these target sizes with multiplicities is
\(L^{2-(4/5)(2-\kappa)-1/10}\gg1\), so one can balance by a unit
and multiply by a positive integer of the required size. For a second
step \(h_2\) multiply \(h_1\) by a fixed integral element nonreal at
\(v_0\). At least one step \(h_i\) makes an angle bounded away from
\(0,\pi\) with \(W_{v_0}\). Assign each admissible \(w\) to one
such step.

For fixed \(c\) and step \(h_i\), no three assigned values occur
among \(w_*+j h_i,\ 1\le j\le J\). Suppose the indices are
\(j_1<j_2<j_3\), and take corresponding entries \(b_{1,k}\).
Form the linear combination
\[
  E=(j_2-j_3)b_{1,1}+(j_3-j_1)b_{1,2}+(j_1-j_2)b_{1,3}.
\]
It belongs to the fixed ideal \(I^2\mathfrak t^{-1}\). The coefficients
annihilate affine functions of \(j\). At a complex place with
\(\beta_v>4\kappa\), every point of the segment has
\(|W|\gg ZL^{-2\kappa}\) since \(J|h_i|/Z\ll L^{2\kappa-u_v}\).
The second derivative of \(W/\bar W\) along this line is
\(O(L^{-2u_v+4\kappa})\). By \eqref{eq:field33} and the divided difference formula,
\[
  |E_v|\ll Z y_v L^{-4\beta_v/5+10\kappa}.
\]
At the remaining places the same estimate follows from
\(|b_1|\ll Zy_v\). Therefore
\[
  \mathcal N E\ll L^{2+2\kappa-(8/5)(2-\kappa)+10d\kappa}=o(1),
\]
so \(E=0\). On the other hand at \(v_0\) the second divided difference
of \((W_*+j h_i)/(\bar W_*+j\bar h_i)\) at the three indices has
absolute value
\[
  \frac{|h_i|\,|h_i\bar W_*- \bar h_i W_*|}{\prod_k |W_*+j_k h_i|}\gg L^{-2u_{v_0}} .
\]
Indeed the numerator's cross term is unchanged upon shifting the
base to the first point, where the angle condition holds, and all
three moduli are comparable and \(O(Z)\). In \(E\) this divided
difference is multiplied by the nonzero integer Vandermonde product
up to sign. The main term of \eqref{eq:field33} thus contributes
\(\gg Zy_{v_0}L^{-2\kappa-2u_{v_0}}\), while the errors cost
\(O(Zy_{v_0}L^{-\beta_{v_0}+4\kappa})\). The difference of exponents
is positive since \(\beta_{v_0}-2u_{v_0}\ge 2/(5d)>6\kappa\).
This contradicts \(E=0\).

Each assigned point has \(J\) starts \(w_*\), all in a fixed enlargement
of the box \(|w_v|\ll Z\) because \(J|h_i|\ll Z\). There are \(O(L^2)\)
starts by \eqref{eq:field20}. Thus there are \(O(L^2/J)\) values of \(w\) per
\(c\) for the two steps together. The divisor count after \eqref{eq:field31}
completes \eqref{eq:field32}.

\subsection{Removing the short part}\label{sec:8.3}

We distinguish the radii used to bound the kernel from the smaller
radii used to count matrices. Multiply \(k\) by smooth cutoffs in
every distance, zero below
\(X^{-\rho}\), one above \(2X^{-\rho}\), with fixed rescaled profiles.
Denote the result by \(k_*\). In a dyadic decomposition of
\(\max(r_v,1/T_v)\), the upper radii satisfy \(D\gg B^{-1}\),
\(C\gg B_{\mathbb C}^{-1/2}\), and \(|k|\ll B^{1/2}/\sqrt D\).
For \(k-k_*\) take a union over the small place and decrease its
counting radius to at most \(2X^{-\rho}\), retaining the original
kernel bound. Denote the decreased products by \(A',C',D'\).
In particular \(D'\ll X^{-\rho}\).

Put \(\mu=\rho/(2d)\). In the range \(D'\ge L^{-1/3}\) we
retain a factor \(1/N\) in the principal term of \eqref{eq:field31}. In local
module bases the condition on \((c,w,b_1)\) that the matrix preserve
the level line is one nonzero linear equation at each level prime.
For example a line spanned by \((u,v)\) gives
\(cu^2-wuv-b_1v^2=0\). There are \(N^2\) allowed triples of residues
modulo \(\mathfrak n\) by the Chinese remainder theorem. Repeat the
cell count proving \eqref{eq:field31} separately in each triple. For \(c,w,b_1\)
the three counts before residue restriction have box volumes of orders
\(L^2/Y,L^2D',L^2 Y D'\), respectively, using the disk cover there.
Each volume is \(\gg N\) since \(Y\ll L\). Thus even for boxes
translated according to earlier entries, the volume divided by
\(N\) absorbs the additive \(1\) in \eqref{eq:field20} for a
single residue. The
factorization of the discriminant is unchanged. Hence
\[
  G\preceq N^{-1}L^6(A')^2(C')^2,\qquad
  \frac{G}{L^4\sqrt D}\preceq N^{-1}L^{2-\mu}
\]
since \((A')^2(C')^2/\sqrt{D'}=A'\sqrt{D'}\).

For \(D'<L^{-1/3}\) the last term of \eqref{eq:field31}, in units
\(L^4\sqrt D\), is at most \(L^{2-1/6}\), which suffices even
without the index gain. The first term costs \(L^{-2}/\sqrt D\).
For totally real \(F\) the middle term costs at most one.
With complex places it costs at most \(L^{2-\kappa}\) if
\(C'>L^{-2+\kappa}\), since \(A'/\sqrt{D'}=\sqrt{A'}/C'\).
Otherwise the last term in \eqref{eq:field31} is absorbed by \(L^4 A'\).
Taking the geometric mean with \eqref{eq:field32} on this latter term gives
\(G\preceq L^2+L^{4-\kappa/2}\sqrt{A'}\). We need this estimate
only if the reduced distance box meets the original kernel support
in a matrix of determinant \(n^2\) and nonzero discriminant.
For such a matrix the bounds on the imaginary part of the trace
in \eqref{eq:field27} hold with the reduced radii,
so \eqref{eq:field29} gives \(C'\gg L^{-a}\). Hence
\(\sqrt{A'}/\sqrt D\le1/C'\ll L^a\).
Independently, the original dyadic radii give
\(\sqrt{A'}/\sqrt D\le1/C\ll B_{\mathbb C}^{1/2}\).

The zero-discriminant square term costs \(O(L^2(D')^{3/2})\)
in the same units for \(D'<L^{-1/3}\). For larger \(D'\) use
\(w^2=-4b_1c\). After clearing fixed denominators, the integral
multiple of \(c\) divides a fixed multiple of \(w^2\). Thus \(w\)
lies in an ideal, up to a fixed denominator, of norm
\(\gg(\mathcal N c)^{1/2}\), by rounding half the required prime
valuations up. Its count is \(O(1+L^2/\sqrt{\mathcal N c})\).
There are \(\preceq V\) possible nonzero \(c\) of norm \(\asymp V\)
in the box by counting ideals and units, with \(1\ll V\ll L^2\)
up to field constants. Summing and including the \(O(L^2)\)
determinant roots gives \(\preceq L^5\) matrices. Division by
\(L^4\sqrt D\) gives \(\preceq L^{1+1/6}\).

For the first powers use the original radii. If \(D\ge L^{-1}\)
the cost \(M_1/(L^3\sqrt D)\) is \(\preceq L^{3/2}\).
Otherwise \eqref{eq:field30} gives
\(\preceq L^{-1}D^{-1/2}+
\min(L^{a-1}, L^{-1/2} B_{\mathbb C}^{1/2})\).
Determinant one and upper triangular terms together cost
\(\preceq L^{-1}D^{-1/2}+Y\) with their respective normalizations.
For \eqref{eq:field4} and \eqref{eq:field19} collect the logarithmically many boxes, using
\(N\le L^{1/7}\) and, at complex places, \(N\le L^{\kappa/2}\).
In particular \(L^{2-\kappa}\le L^{2-\mu}/N\) in the latter case.
The result is
\begin{equation}\label{eq:field34}
  \begin{aligned}
   \frac{|f(z)|^2}{N}&\preceq
  \frac{B}{L}+\sqrt B\left(\frac{L^{2-\mu}}{N}
  +\mathbf{1}_{m\ge2} L^{-\kappa/2}\min(L^a,B_{\mathbb C}^{1/2})\right)\\
   &\quad{}+L^{-4}\left|\sum_n w_n S_{n^2}(k_*)\right| .
  \end{aligned}
\end{equation}

For \eqref{eq:field4a} the same inequality holds with the last term inside the
parentheses replaced by \(B_{\mathbb C}^{1/2}\), using only
\(N\le L^{1/7}\). Indeed in the small \(D'\) case, the middle term
of \eqref{eq:field31} in the indicated units is at most
\(A'/\sqrt D\le1/C\ll B_{\mathbb C}^{1/2}\) even before \eqref{eq:field32}.
All the other terms obey the required estimates by \(1/7+\mu<1/6\)
and \eqref{eq:field30}.

\section{Cancellation on the varying congruence lattices}\label{sec:9}

We show for both choices of \(L\) that
\begin{equation}\label{eq:field35}
  \left|\sum_n w_n S_{n^2}(k_*)\right|
  \preceq B^{1/2} L^6 X^{-\rho/2}/N.
\end{equation}
The second moment lets the determinant vary without differencing
prime weights. We must track the congruences through this variation
to retain the factor \(1/N\) in \eqref{eq:field35}.

\subsection{Factoring through an intermediate module}\label{sec:9.1}

For each \(J\) sum over pairs \(D_1,D_2:E_J\to E_I\) of integral
maps of determinant \(n\). Require \(D_1\equiv D_2\bmod\mathfrak q\)
and \(D_1\operatorname{adj}D_2\) to preserve the marked lines. For
a compact radial function \(k'\) one has
\begin{equation}\label{eq:field36}
  \sum_J\sum_{D_1,D_2}\psi_J(D_1^{-1}z)
  k'(d(D_1^{-1}z,D_2^{-1}z))
  =\sum_{u\mid n} \mathcal N u\, S_{(n/u)^2}(k').
\end{equation}
Indeed \(\gamma=D_1\operatorname{adj}D_2\) has determinant \(n^2\),
and its congruence to the identity modulo \(\mathfrak q\) is equivalent
to that of the two maps to each other. Adjugates are integral in the
reverse direction because the determinant ideals coincide. The
intermediate image \(D_1 E_J\) contains \(\gamma E_I\) and has
index ideal \((n)\) in \(E_I\). Conversely, given such an image,
choose one determinant-\(n\) map to it by Steinitz as in Section~\ref{sec:7.2}.
Then \(D_2=\operatorname{adj}(D_1^{-1}\gamma)\). All choices are
related by simultaneous right composition with determinant-one
isomorphisms, so the weight sum is 1 by \eqref{eq:field23}.

At a prime of exponent \(j\) in \(n\), write the elementary divisor
exponents of \(\gamma\) as \(k,2j-k\) with \(k\le j\). In that
basis the intermediate modules have triangular column matrices
with diagonal \(\varpi^i,\varpi^{j-i}\) and upper entry modulo
\(\varpi^i\). Containment requires exactly \(0\le i\le k\), since
\(2j-k-(j-i)\ge i\). This gives \(\sum_{i=0}^k(\mathcal N\mathfrak p)^i\)
choices. Multiplying the counts and dividing \(\gamma\) by each
allowable \(u\mid n\) proves \eqref{eq:field36}. Those scalars are units at the
level and 1 modulo the auxiliary ideal.

On the support, \(|k_*|\ll\sqrt B X^{d\rho/2}\). For fixed determinant
\(u^2\) with \(u=1\) or a selected prime, bounded displacement costs
\(\preceq(\mathcal N u)^2+\mathcal N u\,Y\) matrices. Use the two
diagonal entries and the divisor bound, counting the one free entry
directly when the off-diagonal product vanishes. The corrections
\(u\ne1\) on the right of \eqref{eq:field36} summed over \(n\) therefore cost
\begin{equation}\label{eq:field37}
  \begin{aligned}
   &\preceq\sqrt B X^{d\rho/2} L^2
  \{L(L^2+LY)+L^2(1+Y)\}\\
   &\preceq\sqrt B L^6 X^{-\rho}/N.
  \end{aligned}
\end{equation}

Write the columns of either map as \(r=(a_1,c)^t\in J^{-1}E_I\),
\(s=(b_1,d')^t\in J\mathfrak t^{-1} E_I\).
At one place \(D_i^{-1}z=(u,H)\) satisfies
\begin{equation}\label{eq:field38}
  \begin{aligned}
  D_r&=|a_1-cx|^2+|c|^2 y^2,\quad H=|n|y/D_r,\\
  u&=((d'x-b_1)\overline{(a_1-cx)}-d'\bar c\,y^2)/D_r,\\
  |u|^2+H^2&=(|d'x-b_1|^2+|d'|^2 y^2)/D_r .
  \end{aligned}
\end{equation}
These follow from \eqref{eq:field21} and the determinant identity in dimension two.
Replacing \(s\) by \(s+v r\) preserves the determinant and translates
\(u\) by \(-v\). The integral content
\(\mathfrak g=a_1 I^{-1}J+c I J\mathfrak t^{-1}\) divides \((n)\).
At fixed \(r,n\) the differences are \(v r\) with
\(v\in J^2\mathfrak t^{-1}\mathfrak g^{-1}\).

Let \(W\asymp\prod H_v^{e_v}\gg1\) for the first map, grouped dyadically.
By \eqref{eq:field22}, \eqref{eq:field23} and bounded mutual distance both points have
\(H_v\asymp W^{1/d}\), with horizontal coordinates \(O(1)\) for the
first and \(O(W^{1/d})\) for the second. Thus
\begin{equation}\label{eq:field39}
  |a_{1,v}|\ll X\sqrt{y_v}W^{-1/(2d)},\qquad
  |c_v|\ll X y_v^{-1/2}W^{-1/(2d)}.
\end{equation}
The corresponding numbers of second columns per first column are
\(O(\mathcal N\mathfrak g)\) and \(O(W\mathcal N\mathfrak g)\).
For each of the two maps
\[
  \sum_r\mathcal N\mathfrak g
  \preceq L^2/W + L\sqrt{Y/W}+L/\sqrt{YW}.
\]
For both entries nonzero \eqref{eq:field20} gives \(O(L^2/(W(\mathcal N\mathfrak g)^2))\)
choices per content. With one zero the other entry generates a specified
ideal with \(\preceq1\) generators and its norm is bounded by \eqref{eq:field39}.
Also \(W\ll L^2(Y+Y^{-1})\) by nonvanishing of one entry. The pair
count per \(n,W\) is consequently \(\preceq L^4/W+L^2(Y+Y^{-1})\).

Use a smooth cutoff in \(\prod H_v^{e_v}/X^{2d\rho}\) on the first
map, one up to 1 and zero from 2. Retain its complementary part
in dyadic \(W\)-ranges up through \(L^{4/25}\). Discarding the
part beyond that larger cutoff costs
\[
  \preceq\sqrt B X^{d\rho/2}L^6(L^{-4/25}+L^{-1})
  \preceq\sqrt B L^6 X^{-\rho}/N
\]
by the pair count and \(N\le L^{1/7}\). In all retained parts
require both first columns primitive (\(\mathfrak g=\mathcal O\))
with both entries nonzero. A nontrivial content saves \(L\) in the
first term of the preceding single-map sum. The one-entry terms
are \(\preceq L^{3/2}\). Multiplying by \(L^2\) for the other
column, \(O(L^{4/25})\) for \(W\), \(O(L^2)\) for the products and
the bound on \(k_*\) puts these errors within \eqref{eq:field37}.

\subsection{The variable determinant}\label{sec:9.2}

Use scaled coordinates for both columns
\[
  \begin{aligned}
   {[r]_v}&=(a_{1,v}/(X\sqrt{y_v}),c_v\sqrt{y_v}/X),\\
   {[s]_v}&=(b_{1,v}/(X\sqrt{y_v}),d'_v\sqrt{y_v}/X).
  \end{aligned}
\]
The determinant scales by \(X^{-2}\). On the support of the first cutoff
\begin{equation}\label{eq:field40}
  X^{-\rho}\ll\|[r]_v\|\ll1,\qquad \|[s]_v\|\ll X^\rho,
\end{equation}
by \eqref{eq:field38}, since \(D_r/(X^2 y)\asymp\|[r]\|^2\) and the second
column's squared norm is comparable to
\((|u|^2+H^2)\|[r]\|^2\). For fixed primitive \(r,n\), \eqref{eq:field20} bounds
the number of \(s\) in fixed enlargements of \eqref{eq:field40} by
\(O(X^{2d\rho})\) using \(|v_v|\ll X^{2\rho}\) in the difference
\(v r\).

On a complementary dyadic piece we have instead
\(\|[r]_v\|\asymp W^{-1/(2d)},\ \|[s]_v\|\ll W^{1/(2d)}\).

For fixed charts and one of these pieces let \(U_J(n)\) be the restricted
sum on the left
of \eqref{eq:field36} divided by \(\sqrt B\), with \(k'=k_*\). Extend the same
formula to integral \(n\equiv1\bmod\mathfrak q\) in a slightly
larger scaled box, imposing just \emph{inclusion} of the image of
each marked line in that line, even at nonunit determinants.
This extension agrees for the prime products. Let \(\chi\) be
smooth, nonnegative and equal to one on those scaled products,
supported in a fixed annulus at every place, positive coordinates
at real places. Cauchy--Schwarz gives
\begin{equation}\label{eq:field41}
  \left|\sum_{n=pq} w_n U_J(n)\right|^2
  \ll L^2 \sum_{n\equiv1\bmod\mathfrak q}
  \chi(n/X^2)|U_J(n)|^2.
\end{equation}
We extend the sum only after forming the nonnegative square. This
allows determinants divisible by level primes, so the line conditions
below must make sense even for singular reductions.

Expand the moment with four first columns \(\mathbf r=(r_i)_{i=1}^4\).
The second columns lie on the scaled lattice
\begin{equation}\label{eq:field42}
  \mathcal D_{\mathbf r}=
  \{(s_i)\in(J\mathfrak t^{-1}E_I)^4:
  \det(r_i,s_i)\text{ is independent of } i\} .
\end{equation}
It has rank \(5d\) over \(\mathbb Z\). All remaining congruences
cut out an empty set or a coset with translations
\(q_0 \zeta\mathcal D_{\mathbf r}\) in its stabilizer, for a fixed
positive rational integer \(q_0\in\mathfrak q\) and a nonzero
\(\zeta\in\mathfrak n\) with \(|\zeta_v|\ll_F N^{1/d}\), which
exists by Minkowski. Indeed each entry
of \(D_i\operatorname{adj}D_j\) is \emph{linear} in the second columns
at fixed first columns. The line tests are linear modulo each level
prime, and \(\zeta\in\mathfrak n\). This is why we did not require
coprimality on the enlarged sum.

There are \(O(X^{8d})\) first-column tuples by \eqref{eq:field39}, \eqref{eq:field20} and
nonzero entries. Per tuple, even in fixed enlargements of \eqref{eq:field40}
with \(|n_v|\ll X^2\), the number of second-column choices is
\begin{equation}\label{eq:field43}
  \ll X^{2d+8d\rho}
\end{equation}
for the first cutoff, by first counting \(n\), then using primitivity.
On a complementary piece the count per tuple is
\(O(X^{2d}W^2)\), using \eqref{eq:field38} and the horizontal bounds for each
of the two pairs. The latter count remains valid under translations
of size \(O(X^{-1/70}W^{-3/(2d)})\) in the scaled coordinates.
The normalized determinants remain in a fixed annulus, and \eqref{eq:field38}
changes the horizontal coordinates by
\(O(X^{-1/70}W^{-1/d})=o(1)\). We may use fixed enlargements of
all these bounds when counting the shifted points.

We will use two different precisions in approximating real vectors
by lattice points. A coarse approximation lets us recover the level
index in a count. A finer one will be used to differentiate the
phase. Put \(W_0=1\) on the first cutoff and \(W_0=W\) on each
complementary piece. Consider the first minimum of \eqref{eq:field42} in the
scaled norm. For \(h=X^{-\alpha}\) with
\(\alpha=23/50\) or \(81/200\), the number of tuples with
minimum at most \(h\) is
\begin{equation}\label{eq:field43a}
  \preceq (L^{2-\alpha}/\sqrt{W_0})^5 .
\end{equation}
The second value of \(\alpha\) will only be used at \(W_0=1\).

Indeed for such a nonzero vector \((t_i)\) the common determinant
\(u\) is nonzero. Otherwise each \(t_i=v_i r_i\) with
\(v_i\in J^2\mathfrak t^{-1}\) everywhere
\(O(h X^{2/25})\), by primitivity, \eqref{eq:field40} and \(W_0\le L^{4/25}\).
Norms would force all \(v_i=0\). As
\(|u_v|\ll X^2h W_0^{-1/(2d)}\), \eqref{eq:field20} gives
\(O(L^{2-\alpha}/\sqrt{W_0})\) choices of \(u\).

For each \(u\ne0\) count pairs \((r,t)\) with \(\det(r,t)=u\).
The content \(\mathfrak b=t_1 I^{-1}\mathfrak t J^{-1}+t_2 I J^{-1}\)
of the second column divides \((u)\). If both entries are nonzero,
group \(\|[t]_v\|\asymp U_v\ll h\), \(U=\prod U_v^{e_v}\).
By \eqref{eq:field20} there are \(O(L^2U^2/(\mathcal N\mathfrak b)^2)\)
choices per content. Differences in \(r\) are \(v t\) with
\(v\in J^{-2}\mathfrak t\mathfrak b^{-1}\) and
\(|v_v|\ll W_0^{-1/(2d)}/U_v\). This gives
\(O(1+\mathcal N\mathfrak b/(U\sqrt{W_0}))\) choices.
Since \(U\sqrt{W_0}\ll L^{-\alpha+2/25}\), the total is
\(\preceq L^{2-\alpha}/\sqrt{W_0}\). The norm lower bound on
nonzero entries ensures only logarithmically many bins. If one entry
of \(t\) is zero, its content determines the ideal of the other.
There are \(\preceq1\) such generators, one entry of \(r\) is
fixed, and the other costs \(O(L^{3/2}/\sqrt{W_0})\) by \eqref{eq:field39} and
\(1\ll Y\le L\). Taking fourth powers and summing over \(u\)
proves \eqref{eq:field43a}.

When the minimum exceeds \(h\), the covering radius in the real
span satisfies
\begin{equation}\label{eq:field43b}
  \operatorname{rad}(q_0\zeta\mathcal D_{\mathbf r})
  \ll X^{-2+4\alpha+\gamma} W_0^{-3/(2d)} .
\end{equation}
The full scaled lattice of four second columns has covolume
\(\asymp X^{-8d}\). The three scaled determinant differences
give a rank \(3d\) map of norm \(O(W_0^{-1/(2d)})\) by the
first-column bounds. Its image lattice lies in
\((X^{-2}\mathcal O)^3\). By orthogonal projection the kernel
covolume equals the full covolume times the normal Jacobian
divided by the image covolume. Hence it is
\(O(X^{-2d}W_0^{-3/2})\). For the unmultiplied lattice \eqref{eq:field42}
Minkowski's second theorem gives
\[
  h^{4d}\mu_{4d+1}^d\ll X^{-2d}W_0^{-3/2}.
\]
Among \(4d+1\) independent vectors five are independent over
\(F\) before scaling. Multiplication by an integral basis of
\(\mathcal O\) gives \(5d\) independent real vectors with this
same order of length. The scalings commute with field multiplication.
Multiply by \(q_0\zeta\), using \(N^{1/d}\le X^\gamma\), and
round in the parallelepiped. This proves \eqref{eq:field43b}.

\subsection{The level index in the moment}\label{sec:9.3}

Each pair of maps should impose one condition at each level prime.
Where this condition degenerates the first columns must account for
the loss. For each prime dividing \(\mathfrak n\) use local bases and choose a
nonzero linear functional \(\lambda\) annihilating the marked line in
the target. The inclusion condition for pair \(i,j\) is precisely
\[
  \lambda(r_i)\lambda(s_j)-\lambda(r_j)\lambda(s_i)=0
  \pmod{\mathfrak p}.
\]
Indeed the determinant of the two rows \(\lambda D_i,\lambda D_j\)
is, up to scalar, \(\lambda D_i\operatorname{adj}(D_j)\) applied to
a generator of \(\ker\lambda\). This statement also holds for
singular reductions. When both first-column values are nonzero this
equation contributes index \(\mathcal N\mathfrak p\) in \eqref{eq:field42}.
One may translate \(s_i\) by a multiple of \(r_i\) with arbitrary
local residue, using the ideal \(J^2\mathfrak t^{-1}\), without
changing any determinant. The two pairs have disjoint slots.
Chinese remaindering those translations proves independence across
all these tests. Additional congruences can only increase the index.

Let \(\mathfrak e_{12},\mathfrak e_{34}\) be the products, for each
pair, of the level primes where at least one first-column value
vanishes. Put \(E=\mathcal N(\mathfrak e_{12}\mathfrak e_{34})\).
The congruence kernel in \eqref{eq:field42} has index at least \(N^2/E\).
First set \(\alpha=23/50\). On tuples with minimum above
\(X^{-\alpha}\) every coset of this kernel has a representative
of scaled norm \(O(X^{-1/70}W_0^{-3/(2d)})\) by \eqref{eq:field43b}, since
\(2-4\alpha-1/7=3/175>1/70\). Translate the admissible
starts by one such representative for each quotient element.
The images are disjoint. They lie in fixed enlargements counted by
\eqref{eq:field43} or by its complementary-piece variant. Thus the per-tuple
bounds gain the factor \(E/N^2\), also for starts enlarged by
\(O(X^{-1/20})\) in \eqref{eq:field40} for the first cutoff.

We recover the factor \(E\) by counting first columns. Fix the
exceptional ideals and assign each of their primes to a column
of its pair annihilated by \(\lambda\), in \(\preceq1\) ways.
For a given column whose assigned
prime product is \(\mathfrak e\), the line condition cuts the residue
pairs modulo \(\mathfrak e\) down to \(\mathcal N\mathfrak e\)
possibilities. The two entry boxes in \eqref{eq:field39} with \(W_0\) have volumes
of orders \(L\sqrt{Y/W_0}\) and \(L/\sqrt{YW_0}\), both
\(\gg N\) since \(W_0\ll L^{4/25}\) and \(Y\le L\).
Apply \eqref{eq:field20} separately at each residue. The cost for this column is
\(\ll L^2/(W_0\mathcal N\mathfrak e)\). There are consequently
\(\preceq L^8/(W_0^4 E)\) tuples. The factors of \(E\) cancel,
and the number of pairs of exceptional ideals is \(\preceq1\).

We now count the tuples with minimum at most \(X^{-23/50}\)
without claiming an index gain. By \eqref{eq:field43a} there are
\(\preceq L^{8-3/10}W_0^{-5/2}\) of these. For each complementary
piece the moment in \eqref{eq:field41}, without its leading \(L^2\), is therefore
\[
  \preceq X^{d\rho}L^{10}
  (N^{-2}W^{-2}+L^{-3/10}W^{-1/2})
  \preceq L^{10}N^{-2}X^{-2\rho}.
\]
Indeed \(W\gg X^{2d\rho}\), and \(3/10>2/7+3\rho\).
Cauchy--Schwarz handles all these pieces. On the first cutoff the
tuples below the same threshold cost
\(\preceq L^{10-3/10}X^{9d\rho}\) by \eqref{eq:field43}.

For \(W_0=1\) we must also discard tuples with minimum in
\((X^{-23/50},X^{-81/200}]\). Here we can use the index
\(N^2/E\), but an unweighted exception count would lose the factor
\(E\). We prove
\begin{equation}\label{eq:field43c}
  \sum_{\min(\mathcal D_{\mathbf r})\le X^{-81/200}} E
  \preceq L^{8-1/40}.
\end{equation}
In the sum \(\min\) denotes the first minimum. The issue is that a
congruence on \(r\) might impose no condition along the line of
solutions to \(\det(r,t)=u\). In that case the direction of the line
is itself restricted, and the determinant vanishes at the prime.
We use both observations. Put \(\alpha=81/200\).
Fix the exceptional ideals and the assignment of their primes to
columns as above, so the four assigned ideals \(\mathfrak e\) have
product norm \(E\), and a prime is assigned at most twice.
Repeat the proof of \eqref{eq:field43a} with these restrictions on \(r\).

For each column, split \(\mathfrak e=\mathfrak f\mathfrak g'\)
according as the primitive local direction of \(t\) belongs to
the marked line or does not. This direction is obtained by dividing
out the local content \(\mathfrak b\) in a module basis. In
particular \(\mathfrak f\mid(u)\). For fixed \(t,u\), the variation
\(v t\) of \(r\) has primitive direction \(t\) after expressing
the parameter \(v\) in a local generator of
\(J^{-2}\mathfrak t\mathfrak b^{-1}\). Thus at primes of
\(\mathfrak g'\) the condition on \(r\) fixes one residue of
this parameter. Choices of all the ideal splittings cost
\(\preceq1\).

Suppose first that both entries of \(t\) are nonzero. Write
\(\mathfrak f=\mathfrak f_1\mathfrak f_2\) where at primes of
\(\mathfrak f_2\) the coefficient of the first entry in the line
equation is zero and at the others it is nonzero. Count \(t_2\)
first, then \(t_1\), then \(v\) in a translated box. By \eqref{eq:field20} the
three factors are bounded up to constants by
\[
  \frac{LU}{\sqrt Y\,\mathcal N\mathfrak b\,\mathcal N\mathfrak f_2},
  \qquad
  1+\frac{L\sqrt Y\,U}{\mathcal N\mathfrak b\,\mathcal N\mathfrak f_1},
  \qquad
  \frac{\mathcal N\mathfrak b}{U\mathcal N\mathfrak g'} .
\]
The first estimate uses nonvanishing, the second allows one point
per residue box, and the last absorbs 1 by
\(U\mathcal N\mathfrak g'\ll L^{-\alpha+1/7}\).
Their product is
\[
  \ll\frac{L\mathcal N\mathfrak f_1/\sqrt Y+L^2 U/\mathcal N\mathfrak b}
  {\mathcal N\mathfrak e}
  \ll\frac{L^{2-\alpha}}{\mathcal N\mathfrak e}.
\]

If one entry of \(t\) vanishes, the free entry of \(r\) lies in a
specified residue class at the primes of \(\mathfrak g'\). This
costs \(\ll L^{3/2}/\mathcal N\mathfrak g'\) after the generator
choice. This is at most
\[
  \frac{L^{2-\alpha}}{\mathcal N\mathfrak e}
  \sqrt{\mathcal N\mathfrak f}
\]
up to constants, since \(3/2+1/14<2-\alpha\).
The product of these square-root losses is at most the norm of
the least common multiple of the four \(\mathfrak f\)'s, as each
prime occurs at most twice. The common nonzero \(u\) is divisible
by that least common multiple. Therefore \eqref{eq:field20} recovers its norm
in the count of \(u\). Multiplication gives \eqref{eq:field43c} since
\(5(2-\alpha)=8-1/40\). In particular the intermediate range
contributes \(\preceq N^{-2} L^{10-1/40}X^{9d\rho}\) to the moment.

\subsection{Oscillation on each good coset}\label{sec:9.4}

To isolate one oscillating factor we shall move a single horizontal
coordinate at a place of largest frequency. Let
\(T_*=\max_v T_v=X^\theta\), attained at \(v_*\). We have
\(5\le(\log B)/(\log L)\le\theta\le db\), by \(B\le T_*^d\) and \(T_*\le B\).
In an expanded summand of \eqref{eq:field41} choose signs from \eqref{eq:field25} and write
\[
  \begin{gathered}
   \mathfrak a(\mathbf s)e^{iT_* G(\mathbf s)},\qquad
  G=\sum_v (T_v/T_*)\{\pm d_{12,v}\pm d_{34,v}\}, \\
   d_{ij,v}=d((D_i^{-1}z)_v,(D_j^{-1}z)_v).
  \end{gathered}
\]
Here \(\mathfrak a\) includes the two normalized kernels' amplitudes,
all cutoffs and chart weights. It is smooth on the real span with
zero extension off the cutoffs. The arithmetic restrictions are all
in the coset and the fixed first columns.

On any ball of radius \(O(X^{-1/20})\) about a support point we have
\begin{equation}\label{eq:field44}
  \|\partial^j G\|\ll X^{10j\rho}\ (1\le j\le K+1),\qquad
  |\mathfrak a|+\|\partial\mathfrak a\|\ll X^{100K\rho}.
\end{equation}
Indeed in scaled variables \([r]=(\alpha,\gamma)\),
\([s]=(\beta',\delta')\), \(\xi=x/y\), put
\(D_0=|\alpha-\gamma\xi|^2+|\gamma|^2\asymp\|[r]\|^2\).
Formula \eqref{eq:field38} gives
\[
  u=\frac{(\delta'\xi-\beta')\overline{(\alpha-\gamma\xi)}
  -\delta'\bar\gamma}{D_0},\qquad
  H=\frac{|\alpha\delta'-\gamma\beta'|}{D_0}.
\]
The determinant stays on a fixed annulus. Derivatives of \(H\)
of positive order \(j\) cost \(O_j(\|[r]\|^{j-2})\), and \(u\)
is linear with derivative \(O(1/\|[r]\|)\). Heights are bounded
below and both coordinates are \(O(X^{2\rho})\). The metric and
\eqref{eq:field40} keep the distances between \(\gg X^{-\rho}\) and 2 on the
ball. In \eqref{eq:field21} derivatives of order \(j\ge1\) of the hyperbolic
cosine are \(O_j(X^{(4+j)\rho})\), and the \(k\)-th derivative
of the inverse hyperbolic cosine costs \(O_k(X^{2k\rho})\).
This gives the phase estimate. The profiles together cost
\(O(X^{d\rho})\), their first derivative or a distance cutoff adds
at most \(O(X^{11\rho})\) as a factor, and \eqref{eq:field23} and logarithmic
differentiation of the height cutoffs give \eqref{eq:field44}.

Let \(e\) have only one nonzero component, equal to \([r_1]_{v_*}\)
in the first second-column slot at \(v_*\). Its determinant increment
is zero and it translates the first horizontal coordinate there by
\(-1\) per unit of motion. Choose once for this tuple
\begin{equation}\label{eq:field45}
  V\in q_0\zeta\mathcal D_{\mathbf r},\qquad
  \|V-X^{-1/5}e\|\ll X^{-23/100}.
\end{equation}
This is possible by \eqref{eq:field43b} on the remaining tuples, since
\(2-4(81/200)-1/7>23/100\). It is nonzero by \eqref{eq:field40}. The shift
can change the determinant.

One prescribed derivative of the distance may vanish. We use five
consecutive orders. Put \(k_0=\lceil5\theta+5/2\rceil\). At every
support point some \(k_0\le k\le k_0+4\le K\) satisfies
\begin{equation}\label{eq:field46}
  |\partial_e^k G|\gg X^{-2k\rho}.
\end{equation}
The varying term is up to sign \(f_b(s)=\operatorname{arcosh}
(1+(s^2+b)/2)\), where
\[
  s=\frac{\Re(u_1-u_2)}{\sqrt{H_1H_2}},\qquad
  b=\frac{(H_1-H_2)^2+(\Im(u_1-u_2))^2}{H_1H_2}
\]
at \(v_*\), with zero imaginary parts at real places. Its argument
\(s\) moves at speed \(\gg X^{-2\rho}\). Here \(0<s^2+b\ll1\).
For \(P_1=(s^2+b)(s^2+b+4)\), \(g=f_b'=2s/\sqrt{P_1}\), one has
\(\max(|g|,|g'|)\gg1\) by using \(g\) for \(s^2\ge b\), and
\(g'=2(b(b+4)-s^4)/P_1^{3/2}\) otherwise. The identity
\[
  sP_1g'+(sP_1'/2-P_1)g=0
\]
has monic coefficient polynomials of degrees 5 and 4. Differentiate
\(j+4\) times. The coefficient of the lowest derivative \(g^{(j)}\)
is \((j+4)!(j+1)/j!\), the others through \(g^{(j+5)}\) are bounded
in terms of \(K\). Recursing downwards proves that some derivative
among \(g^{(k_0-1)},\ldots,g^{(k_0+3)}\) has absolute value
\(\gg1\). This proves \eqref{eq:field46} also when the heights coincide.

Set \(M=\lfloor X^{3/20}\rfloor\). On any segment
\(\mathbf s+\tau V,\ 0\le\tau\le M\) meeting the support, select
\(k\) at one support point. The displacement is \(O(X^{-1/20})\),
and \(\|X^{1/5}V-e\|\ll X^{-3/100}\). By \eqref{eq:field44} the error in the
normalized directional derivative from both changes is
\(O(X^{-3/100+10(K+1)\rho})=o(X^{-2K\rho})\). Thus for
\(F_1(\tau)=T_*G(\mathbf s+\tau V)\) throughout that segment,
\begin{equation}\label{eq:field47}
  \begin{gathered}
   X^{-b_1-1/100}\le |F_1^{(k)}|\le X^{-b_1+1/100}, \\
   b_1=k/5-\theta\in[1/2,2],\quad 28\le k\le K.
  \end{gathered}
\end{equation}
In particular the sign is constant.

For completeness the sum of \(e^{iF_1(j)}\) on every integer
subinterval of \([1,M]\) is \(O(MX^{-\omega})\).
Take \(r=k-2\) differences with
\(H=\lfloor X^{(b_1-1/8)/r}\rfloor\), of exponent between
\(3/(8K)\) and \(3/32\). For a sum \(S\) supported on the interval
and extended by zero, average \(H\) translates, square and apply
Cauchy--Schwarz. Expanding gives
\((|S|/M)^2\ll H^{-1}+H^{-1}\sum_{h=1}^H |S_h|/M\)
with \(S_h\) the correlation on the overlap. Iterated squaring and
Cauchy--Schwarz give
\[
  (|S|/M)^{2^r}\ll_K H^{-1}+H^{-r}
  \sum_{1\le h_1,\ldots,h_r\le H}|S_{\mathbf h}|/M .
\]
Except for a proportion \(O_K(X^{-1/(32K)})\), all \(h_i\) exceed
\(H X^{-1/(32K)}\). The second derivative of the differenced phase
is the integral of \(F_1^{(k)}\) on a box of sides \(h_i\), inside
the original segment. From \eqref{eq:field47} and the sign, its absolute value
lies between \(X^{-0.18}\) and \(X^{-0.11}\) for large \(X\).

If \(0<\lambda\le|f''|\le\mu'<1\), the corresponding sum on length
at most \(M\) is \(O((1+M\mu')\lambda^{-1/2})\). Indeed \(f'\)
is monotone and meets \(O(1+M\mu')\) neighborhoods of multiples of
\(2\pi\) of radius \(\sqrt\lambda\), each with preimage length
\(O(\lambda^{-1/2})\). On complementary intervals the increments
are monotone and remain between consecutive neighborhoods after
deleting endpoints. Telescope using the reciprocal of
\(e^{i(f(j+1)-f(j))}-1\), whose supremum and variation are
\(O(\lambda^{-1/2})\) there. This proves the stated estimate,
giving \(O(X^{-0.02})\) after division by \(M\) for the good
differences. Taking the \(2^r\)-th root, with the discarded terms
included, proves the claimed \(X^{-\omega}\) saving.

By \eqref{eq:field44} and the segment length the amplitude's supremum plus
variation costs \(O(X^{100K\rho})\). Apply partial summation and
the identity on the admissible coset \(\mathscr C\), for each full
summand \(F_2\),
\[
  \sum_{\mathbf s\in\mathscr C} F_2(\mathbf s)=
  \frac{1}{M}\sum_{\mathbf s\in\mathscr C}\sum_{j=1}^M F_2(\mathbf s+jV).
\]
All starts with a nonzero contribution are in fixed enlargements of
\eqref{eq:field40}, so \eqref{eq:field43} counts even the segments only partly in the support.
Use \eqref{eq:field43} with its factor \(E/N^2\), and the compensating count
of first columns in Section~\ref{sec:9.3}. Including the two exceptional ranges
already bounded there gives
\[
  \begin{aligned}
   &\sum_{n\equiv1\bmod\mathfrak q}\chi(n/X^2)|U_J(n)|^2\\
   &\quad\preceq X^{10d}
  \left(X^{-3d/10+9d\rho}
  +N^{-2}X^{-d/40+9d\rho}
  +N^{-2}X^{-\omega+(100K+8d)\rho}\right)\\
   &\quad\preceq L^{10}N^{-2}X^{-\omega/2}.
  \end{aligned}
\]
Equation \eqref{eq:field41} saves \(X^{-\omega/4}\) after the square root.
Restoring the finite chart sum, \(\sqrt B\), \eqref{eq:field37} and the other
discarded terms proves \eqref{eq:field35}.

\subsection{Optimizing the two choices}\label{sec:9.5}

In \eqref{eq:field34} the signed contribution is now
\(\preceq\sqrt B L^{2-\mu}/N\). For either \(\beta\), since
\(L^3\le B^{1/2+3\eta}N\) and \(l\mu>3\eta\), this costs
\(\preceq B/L\). For totally real \(F\) this accounts for every
term in \eqref{eq:field34}.
For \eqref{eq:field4} with \(m\ge2\), take the first term of the minimum in
\eqref{eq:field34}. The condition \(\sqrt B L^{a-\kappa/2}\le B/L\) follows from
\[
  L^{a+1}\le B^{1/2+(b/2)\eta+\kappa/(3b)},\qquad
  (b/2)\eta+\kappa/(3b)<\kappa/(2b).
\]
For \eqref{eq:field19}, use \(B_{\mathbb C}^{1/2}\) in the minimum and note
\(L^{-\kappa/2}\le B^{-\eta}N^{-1/2}\) since
\(\eta+\nu_F/2<\kappa/12\) for \(m\ge2\). Thus the extra
term after multiplication by \(N\) is bounded by
\(B^{-\eta}N^{1/2}B_{\mathbb R}^{1/2}B_{\mathbb C}\).
For \eqref{eq:field4a} the extra term in the modified \eqref{eq:field34} satisfies
\(\sqrt B B_{\mathbb C}^{1/2}\le B/L\) by hypothesis.
In the first row of the amplifier table \(NB/L=(N/R_F)B^{1-1/b-\eta}\),
and in the second \(NB/L=N^{2/3}B^{5/6-\eta}\).
Combining \eqref{eq:field24}, \eqref{eq:field34}, \eqref{eq:field35} and taking square roots proves \eqref{eq:field4},
\eqref{eq:field19} and \eqref{eq:field4a}. All constants are uniform in the marked lines and no lower
bound on any individual growing frequency has been imposed. This completes the proof of Theorem F.\qed

\section{Exponents and scope}\label{sec:10}

We compare Theorem~F with \cite[Theorems~1 and~2]{BHMM}.
Here \(B\) is the product of Section~\ref{sec:7}, formed from
the Laplace eigenvalues with multiplicities \(e_v\). Over totally
real fields it is comparable to \(B_f\) in Theorem~R.
In these units the two bounds are
\begin{equation}\label{eq:field48}
  \begin{aligned}
   A_F&=B^{5/12}N^{1/3}+B_{\mathbb R}^{1/4}B_{\mathbb C}^{1/2}N^{1/4},\\
   B_F&=(BN)^{1/2-1/(8m-4)}\quad (m\ge2).
  \end{aligned}
\end{equation}
Their first theorem gives a \emph{sum}. For totally real fields only that
theorem is needed and its first term dominates. For \(N\le B^{\nu_F}\)
estimate \eqref{eq:field19} saves \(B^{\eta/2}\) on both terms. For \(m\ge2\)
the ratio of \eqref{eq:field4} to \(B_F\) is
\(B^{-\eta/2}(N^{1/b}/R_F)^{1/2}\le B^{-\eta/2}\), since
\(N^{1/b}\le B^{\kappa/(2b^2)}\) there. In the additional range
of \eqref{eq:field4a} use \(B^{5/12}N^{1/3}\le B_F\) whenever \(m\ge2\).
Thus we obtain the simultaneous saving
\[
  B^{-\eta/2}\min(A_F,B_F)
\]
in the union of the stated ranges, up to the permitted losses, with \(B_F\) omitted for totally real
fields. For other square-free levels one may still use \eqref{eq:field48}.

For the rest of this section take \(F=\mathbb Q\) and \(N\)
square-free. Put \(T=1+|t|\) and \(\theta=\log N/\log T\) for \(T>1\).
For arbitrary level the comparison is instead \eqref{eq:q41}.
For \eqref{eq:field4} one may take \(B\) replaced by \(T\) at the cost of a
constant at the endpoint of the range, since \(B\asymp T\) and
the proof permits \(N\le c B^{\nu_F}\) for any fixed \(c\).
Taking the better of the available estimates gives the following
exponents before epsilon losses.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcc@{}}
\toprule
Range & Exponent in \(T\) & Saving over the minimum in \eqref{eq:comp} \\
\midrule
\(0\le\theta\le1/40\) & \(5/12-\eta/2+\theta/3\) & \(\eta/2\) \\
\(1/40<\theta\le1\) & \(5/12+\theta/3\) & \(0\) \\
\(1<\theta\le4\) & \(1/2+\theta/4\) & \((\theta-1)/12\) \\
\(4<\theta\) & \(1/2+\theta/4\) & \(1/4\) \\
\bottomrule
\end{tabular}
\end{center}

For bounded \(T\), \eqref{eq:q1} gives \(N^{1/4+\varepsilon}\).
For bounded \(N\), \eqref{eq:field4} gives \(T^{5/12-\eta/2+\varepsilon}\), or
\((1+\lambda)^{5/24-\eta/4+\varepsilon}\). Appendix~\ref{sec:barriers}
also considers a stronger hypothetical envelope \(E_{\mathrm{req}}\)
obtained by putting the eigenvalue exponents on \(T\) itself. For
every positive finite \(\theta\), the exponents in the table exceed
those of this envelope even before any additional power saving.
This comparison gives no lower bound for the sup norm.

\appendix
\section{Exponent barriers and the limits of the methods}\label{sec:barriers}

\subsection{Spectral units and endpoints}

Let \(N\) be square-free and \(T=1+|t|\). The classical exponent
\(5/24\) of Iwaniec and Sarnak \cite{IS} is an exponent of the
Laplace eigenvalue. Templier \cite[Theorem~1.2]{T} and Steiner
\cite[Theorem~1]{St} likewise use the eigenvalue for the respective
powers \(5/24\) and \(3/8\). Since \(1+\lambda\asymp T^2\), these
bounds give \(E\) below in probability normalization. For comparison
we place the same numerical exponents on \(T\) to define the
hypothetical envelope \(E_{\mathrm{req}}\).
\[
  \begin{aligned}
   E(T,N)&=\min(T^{5/12}N^{1/3},T^{3/4}N^{1/4}),\\
   E_{\mathrm{req}}(T,N)&=\min(T^{5/24}N^{1/3},T^{3/8}N^{1/4}).
  \end{aligned}
\]
The two estimates defining \(E\) cross at \(N=T^4\), whereas
the two terms of \(E_{\mathrm{req}}\) cross at \(N=T^2\).
One can ask whether, for some fixed \(\delta>0\),
\[
  \|\phi\|_\infty\preceq E_{\mathrm{req}}(T,N)\min(T,N)^{-\delta}
\]
holds uniformly. This remains open here. The conditional exponent
\(1/4\) in the eigenvalue arising from \cite[Theorem~3]{St}
corresponds to \(T^{1/2}N^{1/4}\). Theorem~Q attains this scale
by counting the split shells needed at low height and using the
Fourier expansion elsewhere. This does not establish the full
counting conjecture of \cite{St}.

Area and probability introduce a separate conversion. For area
measure \(dx\,dy/y^2\) the volume is
\(V=(\pi/3)N\prod_{p\mid N}(1+1/p)\). A probability-normalized
form is \(\sqrt V\) times an area-normalized one. Thus area exponents
\(-1/6,-1/4\) give probability exponents \(1/3,1/4\), up to
epsilon. Harcos and Templier \cite[Theorem~1.1]{HT} use area measure in
their large-level estimate. For the hybrid comparison we use Saha's
result on powerful levels \cite{S}. His result for compact arithmetic
surfaces \cite{Sc} has different hypotheses.

Put \(\theta=\log N/\log T\) for \(T>1\), and take \(\eta\)
from the rational specialization of Theorem F. The following is the
\emph{excess exponent} of the upper bound obtained here over
\(E_{\mathrm{req}}\), in powers of \(T\), before epsilon losses.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lc@{}}
\toprule
Range & Excess over \(E_{\mathrm{req}}\) \\
\midrule
\(0\le\theta\le1/40\) & \(5/24-\eta/2\) \\
\(1/40<\theta\le1\) & \(5/24\) \\
\(1<\theta\le2\) & \(7/24-\theta/12\) \\
\(2<\theta<\infty\) & \(1/8\) \\
\bottomrule
\end{tabular}
\end{center}

The excess is strictly positive on every finite ray. The factor \(\min(T,N)^{-\delta}\)
would increase the gap by \(\delta\min(1,\theta)\).
On a fixed ray the epsilon loss can be made smaller than any fixed
power of \(T\). These comparisons concern available \emph{upper bounds}.
They give no counterexample to the desired sup-norm inequality.

\begin{itemize}
\item At \(N=T^2\) the exponents of \(E\), the estimate here, and
  \(E_{\mathrm{req}}\) are \(13/12,1,7/8\), respectively.
  At \(N=T^4\) they are \(7/4,3/2,11/8\).
\item At \(N=1\) the factor \(\min(T,N)^{-\delta}\) equals one. The additional fixed-level
  demand \(T^{5/24-\delta}\) is stronger even than the displayed
  all-ray estimate above. Theorem F gives \(T^{5/12-\eta/2+\varepsilon}\).
\item At bounded \(T\) one has \(N^{1/4+\varepsilon}\), which does imply
  \(N^{1/3-\delta+\varepsilon}\) for \(0<\delta\le1/12\).
  The factor \(\min(T,N)^{-\delta}\) alone cannot force a strict level saving here.
\item A fixed geometric interpolation of \(T^{5/24}N^{1/3}\) and
  \(T^{1/4}N^{1/4}\) with positive weight on the second loses at
  \(N=1\). With any positive weight on the first its level slope
  exceeds \(1/4\), losing against \(E_{\mathrm{req}}\) far out
  on the level ray.
\end{itemize}

Even relative to \(E\), a uniform strict improvement is missing on
\(1/40<\theta\le1\). For \(1<\theta<4\) the saving
\((\theta-1)/12\) degenerates as \(\theta\downarrow1\).

\subsection{A lower bound for the absolute pair count}

For any positive integer \(N\) take \(z=i/\sqrt N\). Every primitive
column gives \(Y_s(z)=\sqrt N/[k_s(Nr^2+s^2)]\le N^{-1/2}\).
Indeed \(Nr^2\ge N\) if \(r\ne0\), while \(r=0\) forces
\(s=\pm1\) and \(k_s=N\). Equality holds for \((1,0)^t\), so
\(H(z)=N^{-1/2}\) and \(K=1\).

In the rational theta integral take \(\ell=1\), \(Y=1/N\),
\(L^2=NT\), \(Z=YL^2=M^2=T\), \(s\asymp1\), \(U\asymp1\)
and \(h\asymp1/T\). Since \(A=L\), \eqref{eq:q25} gives an upper
bound of order \(L^2T\) up to epsilon losses. The factor \(Y\)
in the absolute majorant gives \(T^2\), and restoring the volume
in \eqref{eq:q11} gives the fourth-moment scale \(NT^2\) up to
epsilon losses. At \(N\asymp T^2\) the desired fourth power
would be \(T^{7/2-4\delta}\), requiring a further saving of
\(T^{1/2+4\delta}\) in such a direct argument.

We give a matching lower bound for the absolute pair count.
At this point the conjugated matrix lattice consists of
\[
  \begin{pmatrix}a&\sqrt N b\\ \sqrt N c&d\end{pmatrix},
  \qquad a,b,c,d\in\mathbb Z.
\]
In the coordinates \((a,b,c,d_0)\) of Section~\ref{sec:q3}, distinct from the
entry variables in this display, take a sufficiently small open box
around \((7/10,1/2,1/2,3/5)\), dilated by \(L\).
Then \(L^2<p<2L^2\), the determinant is comparable to \(L^2\),
and \(\sqrt D\asymp L^2\). For \(T\) sufficiently large in terms
of the chosen box there are \(\gg L^4/N\) matrices, uniformly in \(N\),
since in entry coordinates the box contains an axis-parallel
box of comparable side lengths and \(L/\sqrt N=\sqrt T\).
Increasing \(N\) alone does not refine the off-diagonal grid on
the scale of this box.
Group by the integral determinant and by intervals of length
\(c_1 L^4/T\) in \(D\) for a small fixed \(c_1>0\).
There are \(O(L^2T)\) bins. Cauchy--Schwarz gives at least
\[
  \gg \frac{(L^4/N)^2}{L^2T}= L^2 T
\]
ordered pairs, all with \(Y|\sqrt{D_1}-\sqrt{D_2}|\ll c_1\).
This saturates the order of \eqref{eq:q25} even at the transition height.
It is a limitation of discarding the phases and using the size of the
full shell. In particular the example uses only one of the two
lattices after separating the square of a difference. That difference
itself vanishes when evaluated at two identical points. A shorter
spectral window, additional amplification or cancellation in the lift
could change the estimate. The argument gives no lower bound of this
order for any eigenfunction.

A second family explains the height term in the positive count.
At \(z=iH\) with \(H\ge1\) consider the triangular matrices
\[
 \begin{pmatrix}a&b/H\\0&d\end{pmatrix},\qquad
 L\le a,d<2L,\qquad LH\le b<2LH,\qquad a,b,d\in\mathbb Z .
\]
The determinant \(ad\) is independent of \(b\), and
\(p=(a^2+d^2+b^2/H^2)/2\) gives \(L^4/4\le D<36L^4\).
For fixed \(a,d\), distribute the \(\gg LH\) choices of \(b\)
among \(O(T)\) intervals of length \(L^4/T\) in \(D\).
Cauchy--Schwarz and summation over \(a,d\) give at least
\[
 \gg L^4 H^2/T=(L^2T)\,NH^2/T
\]
ordered pairs in common bins. A fixed subdivision into shells
changes only the constant. The ratio \(NH^2/T\) is unbounded,
for example at \(N=1\) and \(H=T^{3/4}\). This precludes
removing all height dependence from this positive majorant.
Cancellation in the theta norm or the cuspidal projection could
still reduce the spectral moment.

The distinction between triangular and parabolic matrices also
matters. The condition \(c=0\) allows, for example, a diagonal
matrix with entries 2 and 1 in a Hecke correspondence. Conversely
\(\left(\begin{smallmatrix}1&0\\N&1\end{smallmatrix}\right)\) is
parabolic with nonzero lower-left entry. Imposing divisibility of
that entry by \(N\) \emph{increases} the ambient covolume by \(N\).
The resulting volume saving need not hold for a lower-dimensional
section.

\subsection{Limitations of the amplifier over a number field}

Write \(B=P^{1/2}\) and \(m=[F:F_0]\) for the largest totally real
subfield \(F_0\). The simultaneous saving over the applicable
bounds of Blomer--Harcos--Maga--Mili\'cevi\'c \cite{BHMM}
holds for all spectral tuples when
\(N\le B^{\nu_F}\), with \(\nu_F=1/40\) for totally real fields
and \(\nu_F=1/(100d(4m-2))\) for \(m\ge2\). For mixed signatures
the proof also gives a saving for \(N\le B^{1/40}\) when
\(B_{\mathbb C}\le B^{2/3-2\eta}N^{-2/3}\). Beyond these regions
a uniform saving for general fields is open in this argument.

Three losses explain the restriction. Let \(L\) be the amplifier
length from Section~\ref{sec:7} and put \(\gamma'=\log N/\log L\).

\begin{enumerate}
\item On the first cutoff the covering argument for the good tuples
   gives radius \(O(X^{-2+4\alpha+\gamma'})\) for
   \(\alpha=81/200\). A shift of size \(X^{-1/5}\) needs
   \(\gamma'<9/50\) for this upper estimate to give a relative
   power saving. The proof uses \(\gamma'\le1/7\).
\item For the coarser approximation one takes \(\alpha=23/50\).
   The small-minimum exception in \eqref{eq:field43a} then costs a relative
   \(L^{-3/10+2\gamma'+9\rho}\) on the first cutoff. The
   intermediate heights are summable because the same estimate
   saves \(W^{-5/2}\) against a cost \(W^2\). Discarding the high
   tail costs \(L^{-4/25+\gamma'+\rho/2}\). The choice \(1/7\)
   leaves room in all these inequalities. There is no claim of
   optimality for this method.
\item Very thin complex boxes use curvature and algebraic separation
   without recovering the full level index. Absorbing these terms
   for arbitrary tuples requires \(N\le L^{\kappa/2}\)
   in \eqref{eq:field34} and the additional inequalities of Section~\ref{sec:9.5}. This explains
   the smaller range for complex places.
\end{enumerate}

For example at \(N=T^2\) over the rationals this amplifier length
would have \(\gamma'=2/(5/6+\eta)\). The small-level shift argument
cannot simply be extended to that regime. Square-freeness is used
both in the cusp description and in the local linear congruences.
The arbitrary-level estimates of Part~I do not extend the
amplified saving of Theorem~F to nonsquarefree levels.

\subsection{Scope of the exact-arithmetic checks}

The companion program \texttt{verify.py} uses integer and rational
arithmetic. It checks the square-free exponent comparison on the
whole rational ray, including the endpoints and the unbounded
cell. For 30 sample pairs of degrees it tests the vertices at
the changes of amplifier length and the boundary of
\eqref{eq:field4a}. Other finite examples concern the lattice
identities, shell counts, congruences and divided differences.

The 759 Taylor coefficients concern the radial equation for \(G\)
before Abel inversion. For the distance function in
Section~\ref{sec:9.4}, the program checks the coefficient of
\(g^{(j)}\) separately. At four rational pairs \((s_0,b)\) it
independently expands \(2s\sqrt{P_1(s_0)/P_1(s)}\) about \(s_0\)
by the binomial theorem and tests the full differentiated identity for
\(0\le j<130\). These tests do not establish the uniform lower
bound in \eqref{eq:field46}.

Ten families of arbitrary-level examples comprise \(184{,}150\)
cases, including cusp orbits, finite Fourier transforms, Hecke
multiplicities, valuation inequalities and the triangular counts.
The rational local tests include \(2\), and the trace pairing
is tested in \(\mathbb Z[(1+\sqrt5)/2]\), of discriminant five. A separate calculation
in \(\mathbb Z[\sqrt2]\) attains the factor \(2^d\) in
\eqref{eq:q40} at the ramified dyadic prime. It tests the pairing
ideal alone. The spectral theory, uniform counts and analytic
estimates are proved in the text.

\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}